\documentclass[a4paper,11pt]{article}
\ifdefined\pdfglyphtounicode\input{glyphtounicode-cmex.tex}\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage{microtype,aliascnt}
\usepackage{tikz}
\usetikzlibrary{plotmarks}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\hypersetup{pdftitle={Attraction and optimality gaps for Whittle's index policy at a singular equilibrium},
 pdfauthor={Haibo Lu},pdfsubject={Synchronous restless bandits with a hard activation budget},
 pdfkeywords={Whittle index, average reward, restless bandits, stationary fluctuations, optimal control}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\dd}{\mathrm d}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\gauss}{\mathcal N}
\newcommand{\opt}{V_N^*}
\newcommand{\Wip}{V_N^{\rm W}}
\newcommand{\loss}{L_N^{\rm W}}
\newcommand{\lossO}{L_N^*}
\newcommand{\gap}{G_N}
\newcommand{\JW}{J_{\rm W}}
\newcommand{\JO}{J_*}
\newcommand{\SW}{S_{\rm W}}
\newcommand{\SO}{S_*}
\newcommand{\sa}{\mathcal A}
\newcommand{\bE}{\bar E}
\title{Attraction and optimality gaps for Whittle's index policy at~a~singular~equilibrium}
\author{Haibo Lu\\ \normalsize Shanghai Institute of Technology}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For $N$ identical synchronous restless bandits, Gast, Gaujal and Yan
conjectured an $O(N^{-1/2})$ loss per arm for Whittle's index policy
relative to the time-average relaxation at a singular attracting
equilibrium. We prove the bound under uniform attraction. Convergence
from every initial population alone allows a loss of order $1/\log N$,
even with four states and positive transition probabilities. The gap
to the best feasible policy has the same order in this example.
At a uniformly attracting cut between distinct indices we identify
the positive leading loss coefficient. Under strict single-arm
optimality a Gaussian average-cost equation gives the corresponding
coefficient for the finite-population optimum without any attraction
assumption. For each loss we extend the expansion through order
$1/N$ under the additional assumption of nondegenerate noise in the
directions relevant to the budget. We exhibit a gain of precisely
this smaller order.
\end{abstract}

\section{Introduction}\label{sec:intro}

Consider $N$ identical restless bandits evolving in discrete time.
At every step a controller must activate exactly $K$ arms. Whittle's
index policy (WIP) \cite{Whittle} ranks the states by the least
subsidy at which leaving the arm passive is optimal. It activates
the $K$ arms with highest indices. Suppose the top states contain, in
equilibrium, exactly the fraction $q=K/N$ of the population. Even if
the population stays close to equilibrium, the controller may face a
shortage of arms in these states at one step and a surplus at the next.
How much reward is lost in these fluctuations, and how much could
a better policy recover?

In the example of Gast, Gaujal and Yan
\cite[Remark~3.1]{GGYpre}, \cite[Remark~2]{GGYauthor}, each arm
resets independently to either of two states with equal probabilities
at each step. Activation in the first state earns one unit.
All other rewards are zero. At $q=1/2$ a relaxation that constrains only average
activity earns $1/2$ per arm. For even $N$, let $B\sim{\rm Bin}(N,1/2)$
count arms in the first state and let $G$ be standard normal.
The WIP loss per arm satisfies
\[
 \sqrt N\,\frac{\E(N/2-B)_+}{N}
 \longrightarrow \tfrac12\E G_+=\frac{1}{\sqrt{8\pi}} .
\]
The central limit theorem and bounded second moments give the limit.
Evaluating the normal expectation in the two remarks requires
the factor $1/2$, the standard deviation of $(B-N/2)/\sqrt N$.
WIP maximizes current reward and actions have no effect on the future.
Thus the attainable gain is zero, as in the last example of
\cite[Section~EC.5.1]{HXexp}.

\subsection{Which attraction hypothesis is needed?}

Under WIP the expected next proportions are a continuous piecewise
affine function of the current proportions. A fixed point is
\emph{singular} if the budget coincides there with the mass of an initial
segment of the priority list. At a regular fixed point the same state
can absorb small budget discrepancies of either sign. For this case
Gast, Gaujal and Yan proved exponential convergence under attraction
and stability \cite[Theorem~3.2]{GGYpre}, \cite[Theorem~3]{GGYauthor}.
In Section~4.2 of both versions they conjecture an $O(N^{-1/2})$ rate
at a singular global attractor. In their notation equation~(10)
defines the loss
\[
 \operatorname{subgap}(N)
 = V_{\rm rel}^{(1)}(\alpha)-V_{\rm WIP}^{(N)}(\alpha)/N .
\]
Here $\alpha$ is the active fraction, the first term is the
single-arm time-average relaxation, and the numerator of the second
term is total WIP reward per unit time.

The conjecture does not repeat the stability quantifiers.
Theorem~3.2 of \cite{GGYpre} requires a common convergence time
for all starting proportions at each prescribed tolerance.
Theorem~3 of \cite{GGYauthor} lists convergence from every start
and Lyapunov stability separately in (iii) and (iv).
Together these are equivalent to uniform attraction. We give the
answers with and without stability.

Throughout the main results the arms have finitely many states, are
indexable, and are irreducible and aperiodic under every deterministic
stationary single-arm rule. Indexability means that the set of states
where passivity is optimal increases with the subsidy. We use a fixed
order for ties. Rewards are long-run averages per arm.
Write $\loss$ for the relaxed value minus the WIP reward, $\lossO$ for
the relaxed value minus the hard-budget optimum, and
$\gap=\loss-\lossO$ for the attainable improvement over WIP.
For fixed arm data and fixed $\alpha=q\in(0,1)$, along integers $N$
with $Nq$ integral, we prove the following.
\begin{itemize}
\item Under uniform attraction, $0\le\gap\le\loss=O(N^{-1/2})$.
At a singular cut between distinct adjacent indices,
$\sqrt N\,\loss$ tends to a strictly positive constant
(\cref{th:uniform,th:stationary}).
\item With convergence from every start alone, both $\loss$ and
$\gap$ can be of order $1/\log N$. Our four-state arm has positive
rational transition probabilities and distinct indices. A change of
priority reduces the loss to order $N^{-1/2}$ (\cref{th:point}).
\end{itemize}
Thus the bound holds with the attraction hypotheses of the exponential
theorems. The stronger assertion obtained by keeping pointwise
convergence alone fails. The example is singular. It leaves open
whether (iii) implies (iv) at a regular point, in connection with
the question following Theorem~3 of \cite{GGYauthor}.

For the upper bound we use a common finite time at which all distances
to equilibrium have at least halved. Local homogeneity extends a
bound on a small sphere down to arbitrarily small distances. In the
four-state example, even the sum of the distances along a deterministic
trajectory is bounded uniformly in its starting point. Yet a small
random error can grow to a fixed size in logarithmic time. A uniform
estimate on the probability of such an excursion gives the lower bound.

\subsection{What can another policy recover?}

Fix a singular equilibrium at a reference fraction $q$. We allow the
implemented fraction to vary in the window
\[
 \alpha_N=K/N=q+\beta_N/\sqrt N,\qquad
 \beta_N=(K-Nq)/\sqrt N,\qquad |\beta_N|\le b
\]
for any fixed $b>0$. We count changes from the equilibrium
actions in units of $\sqrt N$ arms. Near equilibrium WIP changes
actions in at most one of the two states adjacent to the cut.
Under uniform attraction its stationary fluctuations for $\beta_N\to\beta$ converge to
the invariant law of a piecewise affine recursion with Gaussian
innovations. We prove uniqueness of that law even for singular
innovation covariance.

To analyze the hard optimum, suppose that at some price strictly
between the two adjacent indices the equilibrium rule is the unique
optimal deterministic single-arm rule.
Allowing changes in all states gives an average-cost control
problem for the Gaussian recursion. We prove that
$\sqrt N\,\lossO$ is given, up to $o(1)$, by a strictly positive
continuous function of $\beta_N$ (\cref{th:control}). This conclusion
requires no attraction under WIP. We round the limiting controls near equilibrium
and use a feasible return policy elsewhere.

Under both uniform attraction and strict single-arm optimality we can
compare the two leading costs.
If they agree, a smaller gain may remain. For each loss we compute
the next coefficient under its own hypotheses if the innovations are
also nondegenerate after discarding directions that never affect a
future budget under common changes. At this order the transition
variance can distinguish two actions with the same leading cost. We retain the actual
$\beta_N$ in the expansion, since rounding the activation count
can itself affect terms of order $1/N$.

\Cref{tab:rates} compares the examples. In a three-state family we
locate the transition from a gain of order $N^{-1/2}$ to exact optimality.
Taking the decimals in \cite[Appendix~E.1]{GGYpre} as exact, we obtain
different rates at $0.4$ and at the first cut just below it.

The variance example uses passive-set indexability. The indices are
distinct, yet both actions are optimal in state~$4$ at price zero, above
its index $-25/22$. At $-1/2$ only passivity is optimal there. This
violates the active-set nesting required by \cite[Definition~1]{GGK}.
\begin{table}[htbp]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Model at its singular quota & $\loss$ & $\lossO$ & $\gap$\\
\midrule
Two-state reset & $N^{-1/2}$ & $N^{-1/2}$ & $0$\\
Three-state data (\cref{prop:data}) & $N^{-1/2}$ & $N^{-1/2}$ & $N^{-1/2}$\\
Variance reduction (\cref{th:variance}) & $N^{-1/2}$ & $N^{-1/2}$ & $N^{-1}$\\
Unstable cut (\cref{th:point}) & $1/\log N$ & $N^{-1/2}$ & $1/\log N$\\
\bottomrule
\end{tabular}
\caption{Two-sided orders per arm along $N$ with integral $Nq$.}
\label{tab:rates}
\end{table}

\subsection{Related work}

Weber and Weiss \cite{WW} used the stability of a fluid equation in
continuous time. In the synchronous setting, Gast, Gaujal and Yan
\cite[Theorem~13]{GGYmor} establish asymptotic optimality of priorities
from the occupation linear program (LP) under attraction and exponential convergence
under nondegeneracy and uniform attraction. At a deterministic cut
there is no partially active state. The two affine pieces can have
different derivatives there, so the smooth stationary expansion of
Gast, Latella and Massink \cite[Theorem~2]{GLM} does not apply in
general. Concentration up to a fixed time at fixed tolerance, as in
Fu, Moran and Ni\~no-Mora \cite[Theorem~1]{Fu}, also leaves the
stationary scale undetermined.

For a fixed active fraction, write $V$, $\opt$ and $V_N^\pi$ for the
per-arm values of the relaxation, the hard optimum and a feasible
policy $\pi$. For rational transitions under their recurrence assumption,
Gast, Gaujal and Yan \cite[Theorem~1]{GGYauthor} give
$\lossO=V-\opt=O(N^{-1/2})$.
Hong, Xie, Chen and Wang \cite[Theorems~1--2, (7)--(8)]{HX} bound
$\opt-V_N^\pi$ by $O(N^{-1/2})$ for the set-expansion and ID policies
from every initial state. Their Assumption~1 requires an LP optimum
inducing an aperiodic unichain on one arm. The proofs on pp.~18
and~25 give the stronger comparison
\[
 0\le\lossO\le V-V_N^\pi=O(N^{-1/2}).
\]
Indeed the proof of \cite[Theorem~5, Section~5.2, before (19)]{HX}
bounds $R^{\rm rel}-R(\pi,S_0)=V-V_N^\pi$ for initial state $S_0$. Retaining this intermediate difference in the Ces\`aro argument
of \cite[Appendix~D]{HX} gives the general case.
At a singular cut under strict single-arm optimality,
\cref{th:control} identifies the positive leading coefficient of
$\lossO$ and gives a feasible policy attaining it.

Theorems~1 and~2 of \cite{HXexp} both require an aperiodic unichain
and exactly one \emph{neutral} state at the chosen LP optimum
(Assumptions~1--2). Both actions have positive mass in that state.
Under local stability and the stated feasibility and rounding
conditions, Theorem~1 gives exponentially small loss to the relaxation
for a two-set policy.

Theorem~2 concerns the regular unstable class in
\cite[Definition~2]{HXexp}. The LP optimum must be unique with full
state support. Their matrix $\Phi$ in (7) must have an eigenvalue
outside the unit circle and none on it. Part~(c) concerns one step under
LP priority near the optimal state distribution. Conditional on the
current states and actions, the mean absolute error of the affine
prediction in every unit direction orthogonal to that distribution
must be at least $c/\sqrt N$ for some common $c>0$.
Theorem~2 gives $V-V_N^\pi=\Omega(N^{-1/2})$ for every policy with a
long-run average and every starting state. This yields no lower bound
on $\gap$. In \cref{th:point} the unique LP optimum at the cut is
deterministic, so there is no neutral state.

Hong, Zhang, Xie, Chen and Wang \cite[(1)--(2), Theorem~1]{HZ} use
resource upper bounds and obtain an $O(1/N)$ loss to their relaxation
for a two-set policy under Assumptions~1--3 and a rounding condition.
An exact activation count here does not imply that their LP exhausts
the budget. Suppose a single activation constraint is tight at the chosen
deterministic LP optimum with full support on $d$ states. With binary
actions the system in \cite[(6)--(7), Assumption~2 and Remark~1]{HZ}
sets $d$ unused state-action masses to zero and prescribes $d$ state
marginals and one budget equality. Its $2d\times(2d+1)$ matrix $C^*$ lacks full column rank.

Yan, Wang and Ying \cite[Theorems~4.1 and~4.2]{YWY} use Gaussian
approximation to compare policies with the finite-horizon optimum
and exhibit an inverse square root gap for a class of fluid policies.
Our comparison concerns stationary average reward. It requires
control of invariant laws and of integer policies over arbitrarily
long horizons. For recovery we adapt the allocations of Yan
\cite[(13)]{Yan} and Goldsztajn and Avrachenkov \cite[(15)]{GA}.

\paragraph{Organization.}
\Cref{sec:uniform,sec:point} settle the two readings of the rate
conjecture. \Cref{sec:chain,sec:control} derive the two leading
coefficients, which we compare in \cref{sec:examples}.
\Cref{sec:second,sec:variance} determine the next term and exhibit
a gain due to variance reduction. The appendices prove the one-step
approximation estimates.

\paragraph{Conventions and notation.}
State counts and probability vectors are columns. Transition matrices
are row stochastic. We write $\1$ for the vector of ones, $e_i$ for a
coordinate vector and $z_+=\max(z,0)$. We use Euclidean norms unless
specified. Constants in bounds may change between occurrences.
The symbols $O$, $o$ and $\Theta$ refer to $N\to\infty$ for fixed arm
data unless another limit is indicated. Theorem and equation numbers
for the references follow the manuscript versions listed in the
bibliography.

\section{Uniform attraction and the loss to the relaxation}\label{sec:uniform}

We first identify the reward at a fixed point and then bound the
distance of the stochastic population from that point. This gives
the upper bound without a linearization across the cut.

\subsection{Actions, prices and occupation measures}

An arm in state $i\in\{1,\ldots,d\}$ receives a bounded reward $r_i^a$
and moves according to row $i$ of $P^a$, where $a=1$ means active and
$a=0$ passive. Write $\pi_i^a$ for this row as a column. The controller
observes all states at integer epochs and selects exactly $K=N\alpha$
arms, $0<K<N$. Transitions are simultaneous and conditionally independent
given the history and the chosen actions.

Each deterministic stationary rule on one arm is assumed to induce one
aperiodic communicating class containing all states. The single closed
class requirement of \cite[Section~2.1]{GGYpre} is stated for the
population in \cite[Section~2.1]{GGYauthor}. That hypothesis implies
ours. Indeed, one may apply any prescribed rule to the first arm,
filling the remaining $K-a$ places from the other arms. The autonomous
first coordinate inherits irreducibility and aperiodicity.

Fix any initial law. Let $\opt(\alpha)$ be the supremum over
nonanticipating policies of the upper Ces\`aro average of expected
per-arm rewards. A deterministic stationary policy attains this value
as a limit, as required for the formulation in \cite[(2)--(3)]{GGYpre}.
Here is a finite-state argument that also permits several population
classes. In the discounted problem a common deterministic stationary
rule is optimal along a sequence of discount factors $\theta\uparrow1$,
by Bellman contraction and finiteness. For this rule with matrix $Q_f$
and reward $r_f$, $(I-\theta Q_f)^{-1}r_f$ is rational in $\theta$
and $O((1-\theta)^{-1})$. Thus its expansion is
$g/(1-\theta)+h+O(1-\theta)$.
For any rule with transition matrix $Q$ and reward vector $r$ the first
two Bellman comparisons give
\[
 Qg\le g,\qquad r+Qh-h\le g+C(g-Qg).
\]
In rows with $Qg=g$ the constant term gives the second inequality
directly. A finite $C$ covers all other rows. Both are equalities for
the selected rule. Thus expected $g$ is nonincreasing under every
policy, and summation bounds the upper average by the initial mean of
$g$, attained by that rule. The proof applies to counts, since
feasibility, rewards and next-count laws depend only on the state and
action counts. Labeled policies can randomize over these counts using
the history and have the same upper bound.

In the single-arm problem let $\nu$ be a charge for activation,
equivalent up to a constant to a subsidy for passivity. The optimal
average $g_\nu$ and bias $h_\nu$ satisfy
\begin{equation}\label{eq:arm}
 g_\nu+h_{\nu,i}
   =\max_{a=0,1}\{r_i^a-\nu a+(\pi_i^a)\T h_\nu\}.
\end{equation}
Indeed the preceding argument gives constant gain by irreducibility.
The \emph{slack} of an action is the left side minus its term on
the right. Under every optimal deterministic rule the stationary
mean slack is zero. Since all states recur, the rule uses only
maximizers, and conversely any maximizing rule is optimal. The bias
normalized by $h_{\nu,1}=0$ is unique by the Poisson equation of any
such rule. It is continuous piecewise affine in $\nu$ since each
rule's gain and normalized bias are affine and its optimality interval
is closed.

In particular, passivity in a given state has zero slack exactly
when some optimal deterministic rule is passive in that state.
This identifies the set used to define the index in
\cite[Definition~2.1]{GGYpre} and \cite[Definition~1]{GGYauthor}.
\begin{definition}\label{def:index}
The arm is \emph{indexable} if the set of states where passivity
maximizes \eqref{eq:arm} increases by inclusion with $\nu$. The
\emph{Whittle index} $\nu_i$ is the infimum of the prices at which
$i$ belongs to this set.
\end{definition}

We assume indexability. The constant-action rules have price-independent
normalized biases, so they are strictly optimal at the respective
price extremes. Thus indices are finite, and by continuity there is
indifference at $\nu_i$. Activity is optimal below $\nu_i$ and
passivity above it. We allow additional indifference above $\nu_i$.
The stronger convention in \cite[Definition~1 and Appendix~A.1]{GGK}
requires nesting of the active sets of every pair of Bellman optimal
rules at strictly ordered prices. It excludes these additional ties.

For the time-average constraint in \cite[(5)]{GGYpre} and
\cite[(4)--(5)]{GGYauthor} we allow stationary randomization.
The deterministic stationary rules of \cite[Section~2.1]{GGYauthor}
suffice for the hard problem. On one arm they need not realize a
prescribed average activity. In the two-state reset, for instance,
they realize only $0,1/2,1$.
Since the masses in \cite[(6)]{GGYauthor} sum to one, we read its
objective per arm, consistently with Theorem~1 and (10) there.
With $z_i^a$ the mass in state $i$ using action $a$, the LP is
\begin{equation}\label{eq:lp}
 \begin{aligned}
 V(\alpha)&=\max_{z\ge0}\ \sum_{i,a}r_i^a z_i^a,\\
 &\sum_a z_j^a=\sum_{i,a}z_i^a P^a_{ij}\quad(1\le j\le d),
 \qquad \sum_{i,a}z_i^a=1,\qquad \sum_i z_i^1=\alpha .
 \end{aligned}
\end{equation}
Every limit of expected time-averaged occupation fractions satisfies
balance by telescoping state counts. Conversely, conditioning $z$ on
the state gives a randomized rule, arbitrary in zero-mass states.
Its matrix contains the support of a deterministic rule and hence
is irreducible. Its stationary occupation is $z$, so independent copies realize
the time-average constraint almost surely by the finite-chain
ergodic theorem.
The value $V$ is concave piecewise affine and Lipschitz on $[0,1]$,
by projection of the compact occupation polytope onto activity and
reward. Writing $\Wip$ for the WIP average, we have
\begin{equation}\label{eq:gaps}
 \loss=V-\Wip,\qquad \lossO=V-\opt\ge0,\qquad
 \gap=\opt-\Wip=\loss-\lossO\ge0 .
\end{equation}

\subsection{The priority map}

Label states in decreasing index order. Gast, Gaujal and Yan assume
distinct indices in \cite[Section~3.1]{GGYpre} and
\cite[Section~3.1]{GGYauthor}. We break ties by fixing a strict order
of states, as discussed in footnote~2 of both versions. Any
nonanticipating choice among arms in the same state gives the same
count law. For state proportions $m$ in the simplex $\Delta$,
the active fractions, expected next proportions and reward under WIP
are
\begin{equation}\label{eq:map}
 \begin{aligned}
 a_i&=\min\{m_i,(\alpha-\textstyle\sum_{j<i}m_j)_+\},\\
 F_\alpha(m)&=\sum_i\big[(m_i-a_i)\pi_i^0+a_i\pi_i^1\big],\\
 R_\alpha(m)&=\sum_i\big[(m_i-a_i)r_i^0+a_i r_i^1\big].
 \end{aligned}
\end{equation}
These functions are jointly Lipschitz and piecewise affine in
$(m,\alpha)$ with finitely many pieces. The empirical proportions
$M$ form a finite Markov chain, so expected Ces\`aro rewards converge.

\begin{definition}\label{def:cut}
At a reference quota $0<q<1$, a fixed point $p=F_q(p)$ is
\emph{singular} if $\sum_{i\le j}p_i=q$ for some $j$, called the
\emph{cut}. Otherwise it is \emph{regular}. We say that $p$ is
\emph{uniformly attracting} if
\begin{equation}\label{eq:uniform}
 \lim_{n\to\infty}\sup_{m\in\Delta}\norm{F_q^n(m)-p}=0 .
\end{equation}
\end{definition}

At a fixed point the fractions in \eqref{eq:map} satisfy
\eqref{eq:lp}, so $p$ has full support and any cut is unique. Take $\nu$ equal to the
index of the partially active state, or any $\nu\in[\nu_{j+1},\nu_j]$
at a cut. All actions used have zero slack. Averaging
\eqref{eq:arm} over any feasible occupation bounds its reward by
$g_\nu+\nu q$, with equality here. Hence
\begin{equation}\label{eq:value}
 R_q(p)=V(q)=g_\nu+\nu q .
\end{equation}

On the compact simplex, \eqref{eq:uniform} is equivalent to convergence
from every start and Lyapunov stability, meaning that for every
$\varepsilon>0$ all iterates from a sufficiently small neighborhood
of $p$ lie within $\varepsilon$ of $p$. Indeed uniform attraction
controls late times and continuity controls the finitely many others.
Conversely each start has a neighborhood mapped after finitely many
steps into a stability neighborhood. A finite subcover bounds all
entrance times.

\subsection{A common time for halving the distance}

For discrete-time conewise linear inclusions Shen and Hu
\cite[Theorem~3]{SH} prove equivalence of asymptotic and exponential
stability in their strong sense. Here a scaling argument gives a
direct estimate on the entire simplex, comparing each orbit only
with $p$.

\begin{lemma}\label{lem:block}
For a continuous map $F:\Delta\to\Delta$ affine on each of finitely many closed
polyhedra covering $\Delta$, uniform attraction to a fixed point $p$
implies that for some integer $h\ge1$,
\begin{equation}\label{eq:block}
 \norm{F^h(m)-p}\le\tfrac12\norm{m-p}\qquad(m\in\Delta).
\end{equation}
\end{lemma}
\begin{proof}
Choose a radius $R>0$ such that all pieces meeting the relative
$R$-ball contain $p$. In this ball,
$F(p+t v)-p=t(F(p+v)-p)$ for $0\le t\le1$, by affinity on the
segment. By stability choose $0<r<R$ so that orbits from the closed
$r$-ball stay in the $R$-ball. Decrease $r$ so that every feasible
ray from $p$ remains feasible to radius $r$ (the other bounding
hyperplanes are a positive distance away). Choose $h$ so that
$F^h(\Delta)$ lies within $r/2$ of $p$. This suffices outside the
$r$-ball. Inside, scale the whole orbit from radius $r$ on the same
ray by the factor $\norm{m-p}/r$ about $p$.
\end{proof}

The estimate persists under the one-step sampling errors with a shift
for a possibly different implemented quota.
\begin{theorem}\label{th:uniform}
Assume \eqref{eq:uniform}. There are $c,C>0$, depending only on the
arm, order and $q$, such that for every $N$, $0<K<N$ and
$\alpha=K/N$, every invariant WIP law satisfies
\begin{equation}\label{eq:tail}
 \Prob\{\norm{M-p}>C\abs{\alpha-q}+u\}\le C e^{-cNu^2}
 \qquad(u\ge0).
\end{equation}
For every initial law,
\begin{equation}\label{eq:upper}
 0\le\gap(\alpha)\le\loss(\alpha)\le C(N^{-1/2}+\abs{\alpha-q}).
\end{equation}
At $\alpha=q$ the upper bound improves to $C e^{-cN}$ for a regular
point or a cut with equal adjacent indices.
\end{theorem}
\begin{proof}
Apply Hoeffding's inequality conditionally in each coordinate to get
\[
 \Prob\{\sqrt N\norm{M'-F_\alpha(M)}>z\mid M\}\le C e^{-cz^2}
 \qquad(z\ge0).
\]
Compare $h$ steps with the $F_q$ orbit from $M_n$.
By joint Lipschitz continuity and \eqref{eq:block}, for
$D_n=\norm{M_n-p}$,
\begin{equation}\label{eq:stochblock}
 D_{n+h}\le D_n/2+C\abs{\alpha-q}+Z_n/\sqrt N,\qquad
 \E e^{c Z_n^2}\le C ,
\end{equation}
where $Z_n$ is a constant times the maximum scaled error in the block.
After $k$ blocks, the noise in units of $N^{-1/2}$ is bounded by a
sum with weights $1,1/2,\ldots,2^{1-k}$. Half this sum still has a
uniform exponential square moment by convexity, placing the missing
weight at zero. The initial term is bounded by
$2^{-k}\operatorname{diam}(\Delta)$. Letting $k\to\infty$ in
stationarity gives \eqref{eq:tail}.

Integrate \eqref{eq:tail} and use \eqref{eq:value} and the Lipschitz
bounds for $V,R$. This proves \eqref{eq:upper} in each invariant law,
hence in the Ces\`aro limit from each start. For the last assertion,
in a neighborhood of $p$ all actions used have zero slack at the
same price as at $p$. At a tied cut both adjacent states are
indifferent. The stationary mean slack equals $\loss(q)$ by balance
and \eqref{eq:value}, so only the exponentially unlikely complement
contributes.
\end{proof}

Rounding $Nq$ to either adjacent integer changes $V$ by $O(N^{-1})$
and is covered by \eqref{eq:upper}. Independent redraws from the
two integers at each step with mean $Nq$ give a different budget
constraint. In that case \eqref{eq:stochblock} holds with
$\abs{\alpha-q}$ replaced by $1/N$, and the relaxation uses $V(q)$.

The inverse square root bound also holds with transient states if
each deterministic rule has one recurrent class and indexability uses
the Bellman maxima of \eqref{eq:arm}. Indeed the single-arm gain is
still constant. For two biases, the states of maximum difference
are closed under a maximizing selector for the first, and those of
minimum difference under one for the second. If disjoint, combining
these selectors contradicts the single-class assumption. This gives
bias uniqueness up to constants and the same piecewise affine
description by Bellman optimal selectors. Randomized rules still have
one recurrent class by support inclusion. Thus \eqref{eq:value} and
the proof through \eqref{eq:upper} remain valid even on a face.
We use full recurrence in the rest of the paper.

\section{A pointwise attractor with logarithmic losses}\label{sec:point}

Stability was used in \cref{lem:block} to keep an entire small orbit
within the region of homogeneity. Here a trajectory starting
arbitrarily close to equilibrium can reach a fixed distance before
returning. Sampling errors initiate this excursion often enough
to change the order of the stationary loss.

\begin{theorem}\label{th:point}
There is an indexable four-state arm with positive rational transition
probabilities and distinct indices for which, at $q=7/48$, every
orbit of $F_q$ converges to a singular, Lyapunov unstable fixed point.
As $N$ grows through multiples of $48$,
\begin{equation}\label{eq:log}
 \loss(q)=\Theta(1/\log N),\qquad
 \lossO(q)=\Theta(N^{-1/2}),\qquad
 \gap(q)=\Theta(1/\log N).
\end{equation}
\end{theorem}

\subsection{The priority order and its dynamics}\label{subsec:gain}

Use three destination groups $1,\{2,3\},4$. Within the middle group
the next state is $2$ with probability $t=1/8$ and $3$ otherwise.
The table gives the passive rows and the only row that changes on
activation.
\begin{equation}\label{eq:rows}
 \begin{array}{c|ccc}
    &1&\{2,3\}&4\\ \hline
  1&37/48&1/48&10/48\\
  2&13/16&1/16&2/16\\
  3&41/336&293/336&2/336\\
  4&1/48&1/48&46/48\\ \hline
  2\ \mathrm{active}&1/16&13/16&2/16
 \end{array}
 \qquad r^0=0,\qquad
 r^1=(1,3/4,-1,-2)\T .
\end{equation}
Averaging passive rows $2,3$ in proportions $t,1-t$ gives
$(10,37,1)/48$. The invariant group masses under passivity are
$(7,4,37)/48$. Let $p$ be the corresponding four-state distribution
with the prescribed split.

In states $1,3,4$ the indices are simply $1,-1,-2$. To assess state
$2$, leave it passive and maximize the immediate charged rewards
elsewhere. The row
$z=(-6,3,21,-18)/8$ satisfies
$z\1=0$ and $z(I-P^0)=(P^1-P^0)_{2,\cdot}$.
Multiplying the Poisson equation by $z$ gives the advantage of
activating state $2$,
\[
 \tfrac34-\nu-\tfrac34(1-\nu)_+
 +\tfrac{21}8(-1-\nu)_+-\tfrac94(-2-\nu)_+ .
\]
Averaging the old Poisson equation under the new rule cancels
the bias except for the changed row. Thus the gain change equals
this advantage times the new stationary probability of state $2$.
The expression is strictly decreasing and vanishes at zero. Since
the other rows have the same transitions under both actions, this
comparison proves indexability with indices $1,0,-1,-2$.
Activating state $1$ alone preserves $p$ and $V(q)=q$.

For a composition $m$ put
\[
 x=q-m_1,\qquad y=m_2+m_3-1/12,\qquad u=\min(x_+,m_2).
\]
Here $u$ is the fraction activated in state $2$. Since the reward on
each activation outside state $1$ lies in $[-2,3/4]$,
\begin{equation}\label{eq:lossx}
 \tfrac14 x_+\le q-R_q(m)\le3x_+ .
\end{equation}
After one deterministic step the middle group has the prescribed
split. Thereafter $m_2=t(y+1/12)$ and \eqref{eq:rows} gives
\begin{equation}\label{eq:xy}
 \binom{x'}{y'}=D\binom xy+\binom{2b}{g}u,\qquad
 D=\begin{pmatrix}\rho&-a\\0&\rho\end{pmatrix},\qquad
 (\rho,a,b,g)=(\tfrac34,\tfrac3{16},\tfrac38,\tfrac34).
\end{equation}

Put $w=bx-ay$. On $0\le x\le m_2$ we have $u=x$, so $ag=b^2$
gives
\begin{equation}\label{eq:jordan}
 x'=\lambda x+w,\qquad w'=\lambda w,\qquad \lambda=\rho+b=9/8.
\end{equation}
On the ray $y=2x>0$, we have $w=0$ and $x\le m_2$ up to $x=1/72$.
Thus from $x=\lambda^{-k}/72$ the shortage reaches $1/72$ in $k$
steps, proving instability. \Cref{fig:orbit} uses
$(x_n,y_n)=\lambda^n(1,2)/72$ for $-24\le n\le0$ and
\eqref{eq:xy} thereafter, with $m_{2,n}=t(y_n+1/12)$. Squares mark
exhaustion of state $2$, discs partial use and rings a surplus in state $1$.
\begin{figure}
\centering
\input{iterates}
\begin{tikzpicture}[font=\small,line join=round]
\definecolor{orbitblue}{RGB}{0,93,168}
\definecolor{orbitred}{RGB}{189,68,0}
\definecolor{orbitgreen}{RGB}{0,122,95}
\begin{scope}[x=.188cm,y=1.35cm]
 \draw[black!38] (-25,0) -- (41,0);
 \draw[black!60] (-25,1.96) -- (-25,-1.22) -- (41,-1.22);
 \foreach \i in {-24,-16,-8,0,8,16,24,32,40}
    \draw (\i,-1.22) -- ++(0,-2pt) node[below] {$\i$};
 \foreach \a in {-1,0,1}
    \draw (-25,\a) -- ++(-2pt,0) node[left] {$\a$};
 \foreach \i in {0,9,16}
    \draw[black!30,densely dotted] (\i,-1.22) -- (\i,1.95);
 \node[above right] at (-25,1.96) {Shortage $100x_n$ (percentage points)};
 \node[below] at (8,-1.63) {Step $n$};
 \draw[orbitblue] plot[only marks,mark=*,mark size=1.45pt] coordinates {\excRising};
 \draw[orbitblue] plot[only marks,mark=*,mark size=1.45pt] coordinates {\excFalling};
 \draw[orbitred] plot[only marks,mark=square*,mark size=1.65pt] coordinates {\excSaturated};
 \draw[orbitgreen,thick] plot[only marks,mark=o,mark size=1.55pt] coordinates {\excReturning};
 \node[orbitblue,anchor=west] at (-24,1.35) {$0<x_n<m_{2,n}$};
 \node[orbitred] at (4.5,.54) {$x_n\ge m_{2,n}$};
 \node[orbitgreen,anchor=west] at (23,-.97) {$x_n<0$};
\end{scope}
\end{tikzpicture}
\caption{One deterministic excursion at the four-state cut.}
\label{fig:orbit}
\end{figure}

Nevertheless,
\begin{equation}\label{eq:sum}
 \sup_{m\in\Delta}\sum_{n\ge0}\norm{F_q^n(m)-p}<\infty .
\end{equation}
Ignore the bounded contribution up to the first split. On a negative
run ($x<0$), $u=0$ and $\sum_n\norm{D^n}<\infty$.
A crossing from $x\ge0$ to $x'<0$ requires $y>0$, so $y'>0$ and all
subsequent $x$ are negative. There is at most one nonnegative run.
On any finite portion of it, summing \eqref{eq:xy} and eliminating
$\sum y$ gives, with uniformly bounded endpoint errors,
\[
 \sum x=\left(\frac{2b}{1-\rho}-\frac{ag}{(1-\rho)^2}\right)
 \sum u+O(1)=\tfrac34\sum u+O(1).
\]
Since $0\le u\le x$, the sum of $x$ is bounded. The recursion for
$y$ then bounds $\sum\abs y$ by a geometric convolution. There
are at most two negative runs, and $\norm{m-p}\le C(\abs x+\abs y)$
after the split. This proves \eqref{eq:sum}, hence convergence from
every start.

To get the upper bound on $\loss$, the expected distance between
$M_n$ and $F_q^n(M_0)$ is at most $C L^n/\sqrt N$ for some $L>1$,
by the same one-step comparison as in \eqref{eq:stochblock}.
Sum up to $\lfloor c\log N\rfloor$ for sufficiently small $c>0$.
The errors have bounded sum, so stationarity and \eqref{eq:sum} give
$\E x_+=O(1/\log N)$. Apply \eqref{eq:lossx}.

\subsection{How often does a fixed shortage occur?}

We next prove the reverse bound. We reveal the group of each arm
before revealing its state within the middle group. At time $n\ge1$
let $\mathcal F_n$ be generated by all earlier states and actions
and these current groups. Given $\mathcal F_n$, $NM_2$ is binomial with
parameters $N(M_2+M_3)$ and $t$. Define
\[
 (X,Y,U)=\sqrt N(x,y,u),\qquad W=bX-aY .
\]
The group update using the actual split is
\begin{equation}\label{eq:xyN}
 \binom{X'}{Y'}=D\binom XY+\binom{2b}g U+\xi .
\end{equation}
The error $\xi$ is the sum of the centered next-group noise
(negative first count, positive middle count, scaled by $1/\sqrt N$)
and
$(-29/42,-17/21)\T\sqrt N[M_2-t(M_2+M_3)]$,
by subtraction of the two passive rows. Uniformly in the history,
\begin{equation}\label{eq:force}
 \E[\norm\xi^2\mid\mathcal F_n]\le C,\qquad
 \Prob\{\xi\in B\mid\mathcal F_n\}\ge c_B>0
\end{equation}
for any fixed nonempty open ball $B\subset\R^2$ and all sufficiently
large $N$. The first bound follows from conditional variances.
The split term lies in a fixed compact set with probability at least
$1/2$. Conditional on the split and actions, the remaining noise has
covariance in a compact set of positive definite matrices by positivity
of all three group probabilities in every row. For fixed Fourier
argument $s$, the log characteristic function of the centered sum
is $-s\T C_Ns/2+O_s(N^{-1/2})$ by Taylor expansion, where $C_N$
is its conditional covariance. Along any sequence with convergent
shifts and covariances the translated limit is a nondegenerate
normal. It charges $B$, giving a uniform positive lower bound
on the compact set of shifts by subsequence extraction.

Fix $0<r<1/768$. Count either $x\ge r$ or $M_2<r$ as a hit. The
second event has unconditional probability $O(e^{-cN})$ at every
time $n\ge1$, since every probability of entering state $2$ is at
least $1/384$. Before a hit, every step from $X\ge0$ has $U=X$ and
\begin{equation}\label{eq:jordanN}
 X'=\lambda X+W+\xi_1,\qquad W'=\lambda W+\eta,\quad
 \eta=b\xi_1-a\xi_2 .
\end{equation}

\begin{lemma}\label{lem:hit}
From every group history at $n\ge1$, the conditional probability of
a hit between $n$ and $n+\lceil C\log N\rceil$ is at least $c>0$
for all sufficiently large $N$.
\end{lemma}
\begin{proof}
We treat growth, return and entry into the growing region in turn.
Use local step numbers starting at zero and subscript the errors by
their arrival times. A hit through the split in a step is known by
the next group epoch.

\textbf{Step 1. Growth or exit.}
By \eqref{eq:force} and Markov's inequality, for a sufficiently large
constant $L_0$,
\[
 \Prob\left\{\sum_{j\ge1}\lambda^{-j}(\abs{\xi_{1,j}}+\abs{\eta_j})
       \le L_0/2\ \middle|\ \mathcal F_n\right\}\ge3/4.
\]
Starting from $X,W\ge L_0$, summation of \eqref{eq:jordanN} on
this event gives $W_j\ge\lambda^j L_0/2$ and then
$X_j\ge\lambda^j L_0/2$ up to a hit. From $X\ge0$, $W<-L_0$,
we have $W_j\le-\lambda^j L_0/2$ until a hit or entry into $X<0$.
Since $\abs X+\abs W\le C\sqrt N$, within $C_1\log N$ steps we
have a hit in the first case, and a hit or entry into $X<0$ in
the second, each with probability at least $3/4$. We restart on
the observed stopping event alone, without conditioning on future
errors.

\textbf{Step 2. Return from $X<0$.}
Use the maximum norm and put $z=(X,Y)\T$. Let $m$ be the first
$j\ge0$ with $\norm{v_j}_\infty\le L_0$, where $v_j=D^jz$.
We have $m\le C_2\log N$ since $\norm D_\infty=15/16$.
Through the first crossing to $X_j\ge0$, the deviation from $v_j$
is $\sum_{i=1}^j D^{j-i}\xi_i$. This convolution, defined also
after crossing, has bounded conditional second moment by the $L^2$
triangle inequality and \eqref{eq:force}. With probability at least
$1-C_\epsilon/L_0^2$ it has norm at most
$\epsilon\max(L_0,\norm{v_j}_\infty)$ for all $1\le j\le m$.
Indeed for $j<m$ one has
$\norm{v_j}_\infty\ge L_0(16/15)^{m-1-j}$, giving a geometric
union bound.

Choose $\epsilon$ small and then increase $L_0$. On this event, a
crossing at $1\le j<m$ is impossible if $Y\ge0$, since
\[
 v_{j,1}=\rho^jX-ja\rho^{j-1}Y<0,\qquad
 v_{j,2}=\rho^jY,\qquad
 \abs{v_{j,1}}\ge(a/\rho)\abs{v_{j,2}} .
\]
If $Y<0$ and the crossing has $Y_j\le0$, then $W_j\ge0$. If $Y<0$
but $Y_j>0$, then $\abs{v_{j,2}}\le\epsilon\norm{v_j}_\infty$.
At a crossing this implies $v_{j,1}=\norm{v_j}_\infty$, hence
$W_j\ge[b(1-\epsilon)-a\epsilon]\norm{v_j}_\infty>0$.
Without early crossing the norm at $m$ is at most $2L_0$.
Consequently with probability at least $1/2$ we have a hit or
reach
\begin{equation}\label{eq:enter}
 \{\norm z_\infty\le2L_0\}\ \cup\ \{X\ge0,\ W\ge0\}
\end{equation}
by time $m$.

\textbf{Step 3. Entry.}
From \eqref{eq:enter} or from $X\ge0$, $W\ge-L_0$, one step gives
a hit or $X',W'\ge L_0$ with probability bounded below.
Indeed on a step without a hit the deterministic parts of $X',W'$
in \eqref{eq:xyN} or \eqref{eq:jordanN} are bounded below. The
linear map $\xi\mapsto(\xi_1,\eta)$ is invertible. Use
\eqref{eq:force} on a ball where both components are sufficiently
positive.

From $X\ge0$, $W<-L_0$ first use Step~1 to exit or hit. Use Step~2
whenever the resulting or initial $X$ is negative. Apply Step~3
and then the growth estimate of Step~1. Each lower bound holds
conditionally at the corresponding group stopping time. Multiplication
of these finitely many bounds proves the lemma.
\end{proof}

In stationarity \cref{lem:hit} and a union bound yield
$c\le(1+\lceil C\log N\rceil)(\Prob\{x\ge r\}+C'e^{-c'N})$.
Thus $\E x_+\ge c''/\log N$, which proves the WIP lower bound
by \eqref{eq:lossx}.

\subsection{An order that suppresses excursions}

Only activations in state $2$ change a transition. Moving that state
to the end of the list makes this change exponentially unlikely.

\begin{proof}[Completion of the proof of \cref{th:point}]
Use order $1,3,4,2$. This activates state $2$ only if $M_2>1-q$,
exponentially unlikely after one step since every row gives state
$2$ probability at most $1/8$. In stationarity
\[
 M'-p=(P^0)\T(M-p)+\zeta,\qquad \E\norm\zeta=O(N^{-1/2})
\]
by conditional variances and the activation bound. The powers of
$(P^0)\T$ on the zero-sum space are summable by positivity, so
iteration gives $\E\norm{M-p}=O(N^{-1/2})$. The loss is at most
$3\E x_+$.

Conversely at price $1/2$ every change from activating state $1$
alone has strictly positive slack. At least $\abs{M_1-q}$ of the
population must change action. Given the preceding states and actions,
$NM_1$ is a sum of independent Bernoulli variables with probabilities
bounded away from $0$ and $1$. Its expected absolute distance to
$Nq$ is at least $c\sqrt N$ uniformly. Indeed along any subsequence
the centered sum divided by $\sqrt N$ has further subsequences with
nondegenerate normal limits. Bounded shifts give a positive limiting
lower bound by truncation and unbounded shifts are covered by Jensen's
inequality. Telescoping the bias in \eqref{eq:arm} proves the lower
bound on $\lossO$. Subtraction in \eqref{eq:gaps} gives \eqref{eq:log}.
\end{proof}

\section{Stationary fluctuations at a singular cut}\label{sec:chain}

Under uniform attraction, integration of \eqref{eq:tail} gives
$\E\norm{M-p}\le C(N^{-1/2}+|\alpha_N-q|)$ in every invariant WIP
law. For $\alpha_N=K/N=q+\beta_N/\sqrt N$ with bounded $\beta_N$,
the mean distance is thus $O(N^{-1/2})$. We now identify the limiting
stationary law on this scale and compute the reward loss. Counting
changes from the threshold actions will also allow us to optimize
over policies.

\subsection{The effect of changing one action}

Fix a singular point $p=F_q(p)$ with cut $j$ and write $\ell=j+1$.
Let $H_i=\1_{\{i\le j\}}$, let $P$ have rows $P^{H_i}_{i,\cdot}$,
and put $A=P\T$. We have $Ap=p$, $H\T p=q$. On the space
$E=\{x\in\R^d:\1\T x=0\}$ the powers of $A$ decay exponentially
by irreducibility and aperiodicity. Inverses of $I-A$ act on $E$.

Changing action $H_i$ to $1-H_i$ adds $s_i=1-2H_i$ to the number
of activations and $b_i=\pi_i^{1-H_i}-\pi_i^{H_i}$ to the expected
next counts. Put $B=(b_1,\ldots,b_d)$. For $\nu\in[\nu_\ell,\nu_j]$
write $c_i(\nu)$ for the changed action's slack in \eqref{eq:arm}.
The threshold bias is affine on this interval. Its derivative solves
$(I-P)h'=q\1-H$, so the slope of $c_i$ is
\begin{equation}\label{eq:slope}
 \gamma_i=s_i-b_i\T h'=s_i+H\T(I-A)^{-1}b_i .
\end{equation}
For a singleton interval use the affine extension given by the
threshold Poisson equation. Indifference at the indices gives
\begin{equation}\label{eq:slopes}
 c_j(\nu)=D_j(\nu_j-\nu),\quad c_\ell(\nu)=D_\ell(\nu-\nu_\ell),
 \qquad D_j=-\gamma_j,\quad D_\ell=\gamma_\ell .
\end{equation}

Under \eqref{eq:uniform} both $D_j,D_\ell$ are positive. Indeed the
two local linear parts of $F_q$ on $E$, on the surplus and shortage
sides respectively, are
\[
 A_j=A+b_jH\T,\qquad A_\ell=A-b_\ell H\T .
\]
By the rank-one determinant formula,
$\det(I-A_i)=D_i\det(I-A)$ for $i=j,\ell$. Here $\det(I-A)>0$.
If $D_i\le0$, the characteristic polynomial of $A_i$ has a real
root in $[1,\infty)$. A corresponding real eigenvector cannot lie
in $\ker H\T$ since $A$ is stable. Orient it into side $i$ and
start sufficiently close to $p$ along it. The orbit stays on that
ray through the fixed number of steps in \eqref{eq:block}, without
decreasing its distance, a contradiction.

Whenever $D_j,D_\ell>0$, for small $\delta\ne0$ put $i=\ell$ if
$\delta>0$ and $i=j$ otherwise. Changing a fraction $\abs\delta/D_i$
in state $i$ at the composition
\begin{equation}\label{eq:shift}
 p_\delta=p+\frac{\abs\delta}{D_i}(I-A)^{-1}b_i
\end{equation}
balances the population and gives activity $q+\delta$ by
\eqref{eq:slope}. It is feasible by full support and agrees with
WIP. Thus $p_\delta$ is regular and by \eqref{eq:value} at price
$\nu_i$,
\begin{equation}\label{eq:piece}
 V(q+\delta)=V(q)+\nu_i\delta .
\end{equation}
Neither calculation requires attraction at $p_\delta$.

\subsection{The scale of the budget discrepancy}

Write $t=N^{-1/2}$, $\alpha_N=K/N$, $\beta_N=(\alpha_N-q)/t$.
In finite-system equations take $\beta=\beta_N$. Use
$X=(M-p)/t$ and let $U_i$ be $t$ times the number of changes in
state $i$. Every feasible allocation obeys
\begin{equation}\label{eq:scaled}
 \begin{aligned}
 s\T U&=\beta-H\T X,\qquad 0\le tU_i\le M_i,\qquad U_i/t\in\mathbb Z,\\
 X'&=AX+BU+\xi_N,\qquad \E[\xi_N\mid X,U]=0 .
 \end{aligned}
\end{equation}
Given the full history and current actions, the law of $\xi_N$ still
depends only on $X,U$. Suppose $D_j,D_\ell>0$. For any stationary
occupation of reward $\bar R$, any $\nu\in[\nu_\ell,\nu_j]$ and
all sufficiently small $\abs{\alpha_N-q}$,
\eqref{eq:arm}, \eqref{eq:value} and \eqref{eq:piece} yield
\begin{equation}\label{eq:slack}
 \begin{aligned}
 (V(\alpha_N)-\bar R)/t&=\E[c(\nu)\T U]-k_\nu(\beta),\\
 k_\nu(\beta)&=(\nu-\nu_\ell)\beta_++(\nu_j-\nu)(-\beta)_+ .
 \end{aligned}
\end{equation}
Indeed the mean slack before scaling is $g_\nu+\nu\alpha_N-\bar R$.
Identity \eqref{eq:slack} also holds for limits of expected empirical
occupations since endpoint terms vanish.

In a fixed neighborhood of $(p,q)$ in the original variables WIP
uses $U=w_\beta(X)$, where
\begin{equation}\label{eq:w}
 w_\beta(x)=e_j(H\T x-\beta)_++e_\ell(\beta-H\T x)_+,\qquad
 f_\beta(x)=Ax+Bw_\beta(x).
\end{equation}
For a categorical draw with probabilities $\pi_i^a$, write
$C_i^a=\diag(\pi_i^a)-\pi_i^a(\pi_i^a)\T$. The limiting recursion
on $E$ has fresh independent Gaussian innovations at each step,
\begin{equation}\label{eq:chain}
 X'=f_\beta(X)+Z,\qquad Z\sim\gauss(0,\Gamma),\qquad
 \Gamma=\sum_i p_i C_i^{H_i}.
\end{equation}
The invariant law need not be Gaussian.

For common changes and innovations, state differences evolve by $A$.
A difference is invisible to all subsequent budgets exactly when it
lies in
\begin{equation}\label{eq:quotient}
 \mathcal K=\bigcap_{n\ge0}\ker(H\T A^n|_E).
\end{equation}
Let $\Pi:E\to\bE=E/\mathcal K$ be the quotient map. We identify $\bE$ with the orthogonal
complement of $\mathcal K$ in $E$ and use its Euclidean coordinates.
Since $\mathcal K$ is $A$-invariant, $f_\beta$ induces a map on
$\bE$ and $w_\beta$ depends only on $\Pi x$. Some sharper estimates
will assume
\begin{equation}\label{eq:rank}
 \Pi\,\operatorname{range}\Gamma=\bE .
\end{equation}
This says that $\Pi Z$ has a positive definite covariance.
It holds in particular for strictly positive transition matrices.

\begin{theorem}\label{th:stationary}
At a singular point satisfying \eqref{eq:uniform}, for every
$\beta\in\R$ the recursion \eqref{eq:chain} has a unique invariant
probability $\mu_\beta$. If $\beta_N\to\beta$, then under any sequence of
stationary WIP laws, $X$ converges to $\mu_\beta$ in distribution
and in all absolute moments. For any fixed $\nu\in[\nu_\ell,\nu_j]$ set
\[
 \JW(\beta)=\int c(\nu)\T w_\beta(x)\,\mu_\beta(\dd x).
\]
Uniformly on each bounded interval of $\beta_N$ and over initial laws,
\begin{equation}\label{eq:leadingW}
 \loss(\alpha_N)=t[\JW(\beta_N)-k_\nu(\beta_N)]+o(t).
\end{equation}
The coefficient is continuous and strictly positive at every finite
$\beta$ if $\nu_j>\nu_\ell$. Under \eqref{eq:rank} the error is
$O(t^2)$. For $\nu_j=\nu_\ell$, $\loss(\alpha_N)\le C e^{-cN}$
uniformly for $\abs{\alpha_N-q}$ sufficiently small.
\end{theorem}
\subsection{Uniqueness with singular noise}

Even when a single innovation cannot affect the budget, a later
observation of it can. We use the first such observation to prescribe
a finite sequence of sides of the cut and obtain a common component
of transition laws.

\begin{lemma}\label{lem:unique}
Under \eqref{eq:uniform}, \eqref{eq:chain} has a unique invariant
probability. It has a bounded exponential square moment uniformly
for $\beta$ in compact sets, with a sufficiently small exponent.
\end{lemma}
\begin{proof}
We first obtain an invariant law and locate the first time at which
noise affects the choice of side. We then identify the coordinates
in which a prescribed sequence of sides can produce a density.

\textbf{Step 1. Existence and the first noisy observation.}
Homogeneity near the interior point $p$ and \eqref{eq:block} give
$\norm{f_0^h(x)}\le\norm x/2$ on all of $E$ by scaling. Comparison
over $h$ steps gives \eqref{eq:stochblock} with $D_n=\norm{X_n}$,
$\abs\beta$ in place of $\abs{\alpha-q}$ and noise of order one.
The convexity argument there gives uniform Gaussian tails from zero.
Tight Ces\`aro averages have invariant limit points by continuity
of the transition on bounded continuous functions. The same tail
bound holds for any invariant law since $2^{-k}\norm{X_0}$ tends
to zero in probability.

Let $S=\operatorname{range}\Gamma$ and $\Sigma=\diag(p)-pp\T$.
By $Ap=p$ we have $\Gamma=\Sigma-A\Sigma A\T$ and hence
\begin{equation}\label{eq:gram}
 \sum_{n\ge0}A^n\Gamma(A\T)^n=\Sigma,\qquad
 H\T\Sigma H=q(1-q)>0 .
\end{equation}
Let $m$ be the first $n$ with $H\T A^n S\ne\{0\}$. Write $L=A_j$
and $b=b_j+b_\ell$. Then
\begin{equation}\label{eq:hinge}
 f_\beta(x)=Lx-\beta b_j+b(\beta-H\T x)_+ .
\end{equation}
An input $z_i\in S$ added at arrival time $i$ first affects the
observation $H\T X_{i+m}$ with nonzero linear coefficient
$H\T A^m|_S$. Indeed its variations up to that time are $A^n z_i$
after $n$ further steps, since for $n<m$ they leave the observation
unchanged. Later inputs cannot affect $H\T X_{i+m}$. We can therefore
prescribe any finite sequence of strict signs of $H\T X_k-\beta$
starting at $k=m+1$, using successive inputs.

\textbf{Step 2. Which coordinates can vary?}
Let $\mathcal U$ be the span of the spaces $L^n S$, $n\ge0$,
and $\mathcal R$ its sum with the span of $L^n b$, $n\ge0$.
On $E/\mathcal R$ the update is deterministic affine. The induced
linear map is stable since the projection of $f_0^h$ halves the
quotient norm (take the infimum over lifts). Thus all invariant
laws lie in one affine translate of $\mathcal R$, over the unique
fixed point in the quotient. Choose an origin in that translate.
On $\mathcal R/\mathcal U$ split the induced $L$ into its nilpotent
and invertible parts on $V_0,V_1$, respectively, by taking kernel
and image of a sufficiently high power. Write $J$ for the invertible
restriction and $b_1'$ for the $V_1$ component of the image of $b$.
Every tail of $(J^n b_1')_{n\ge0}$ spans $V_1$, by invertibility and
the definition of $\mathcal R$.

\textbf{Step 3. A common transition component.}
Call a step with $H\T x>\beta$ a surplus step. Choose $r>m$ large
enough that after $r$ consecutive surplus steps the $V_0$ coordinate
is independent of its initial value and the inputs allow arbitrary
variations in $\mathcal U$ in the affine formula.
This follows from nilpotence and the span of $S,\ldots,L^{r-1}S$.
Choose a sequence of surplus steps interspersed with isolated
shortages, with at least $r$ surplus steps before, between and after
the shortages. Choose the numbers $n$ of steps following the shortages
so that the corresponding $J^n b_1'$ span $V_1$. This is possible
by choosing the numbers in increasing order with gaps greater than
$r$, using the tail span property. No shortages are needed if $V_1=0$.

Let $T$ be the terminal time and $k$ any shortage time.
First extend the affine formulas to all inputs, ignoring the sign
constraints. The observation delay and the two uses of surplus
blocks are shown here.
\[
 \begin{array}{rcll}
 z_i\text{ enters }X_i &\longrightarrow& H\T X_{i+m}
    &\text{first observation affected}\\
 X_{k-r}\xrightarrow{r\ \mathrm{surpluses}} X_k
    \xrightarrow{\mathrm{shortage}} X_{k+1}
    &\xrightarrow{n=T-k-1}& X_T
    &J^n b_1'\text{ in }V_1\\
 X_{T-r} &\xrightarrow{r\ \mathrm{surpluses}}& X_T
    &V_0\text{ fixed},\quad\mathcal U\text{ free}
 \end{array}
\]
For each such $k$, the inputs $z_{k-r+1},\ldots,z_k$ vary $X_k$
arbitrarily in $\mathcal U$ without changing its image in
$\mathcal R/\mathcal U$. Since $H\T\mathcal U\ne0$ by Step~1, we can
vary $\beta-H\T X_k$ by any amount. The input blocks are disjoint,
so we prescribe these variations successively, compensating for the
effects of earlier changes. By \eqref{eq:hinge} each unit variation
contributes $J^{T-k-1}b_1'$ to the terminal $V_1$ coordinate. These
vectors span $V_1$. The last $r$ inputs then adjust the terminal
$\mathcal U$ component arbitrarily. Thus the affine map has full
rank on the terminal slice with fixed $V_0$ coordinate.

To respect the strict signs, take any compact set of starts in the
invariant translate. Begin the prescribed steps at time $m+1$.
Choose a reference input sequence from zero for $\beta=0$ by
Step~1, and multiply the inputs by $R>0$. The reference path scales
by $R$. For the given $\beta$ and all the compact starts, deviations
from that path are bounded independently of $R$ by finite-time
Lipschitz continuity, also under any fixed bounded input perturbations.
Allow the first $m+1$ inputs to vary within unit balls around their
centers. The resulting terminal centers for the prescribed affine
steps differ by a uniformly bounded amount. By the full rank just
proved, a fixed sufficiently large ball of variations of the remaining
inputs covers a common unit ball in the terminal affine slice, with
room to spare (use a linear right inverse). Now take $R$ large so
all those perturbations preserve the signs. The joint Gaussian density
on the product of copies of $S$ is bounded below on these compact
input sets. Integrating in the kernel directions of the surjection
and over the first input balls gives a positive common lower bound
times Lebesgue measure on the terminal ball.

If two invariant probabilities differed, the normalized positive
and negative parts of their difference would be mutually singular
invariant probabilities. Indeed their images still have the same
masses and difference, hence give the Jordan decomposition. On a
compact set of positive mass for both, the common component for one
iterate contradicts singularity.
\end{proof}

\subsection{Passage from one step to stationary reward}

We state the sampling estimate also for controls other than WIP.
It will be used for a lower bound on the optimal loss even when the
limiting noise is singular.

\begin{lemma}\label{lem:couple}
Given any counts and allocation in \eqref{eq:scaled}, let
$\Lambda=1+\norm X+\norm U$. There is a coupling with $Z$ of
\eqref{eq:chain} satisfying
\[
 \big(\E\norm{\xi_N-Z}^2\big)^{1/2}\le C t^{1/2}\Lambda .
\]
Under \eqref{eq:rank} one can couple $\Pi\xi_N,\Pi Z$ with root
mean square distance at most $Ct\Lambda$. For the part of $\xi_N$ from
arms retaining their threshold action, the bound $Ct\Lambda$ holds on
$E$ without \eqref{eq:rank}.
\end{lemma}

\Cref{sec:normal} proves this by successive binomial couplings.
For a rate in \eqref{eq:leadingW} we use a Poisson equation on the
quotient. The following argument also specifies how the solution
depends on $\beta$.

\begin{lemma}\label{lem:poisson}
Assume \eqref{eq:uniform} and \eqref{eq:rank}. Write $Q_\beta$ for the kernel of
\eqref{eq:chain}. For $g_\beta(x)=c(\nu)\T w_\beta(x)$ there is a
jointly continuous function $h_\beta(x)$ of $\beta,\Pi x$ such that
\begin{equation}\label{eq:poisson}
 \begin{gathered}
 h_\beta-Q_\beta h_\beta=g_\beta-\JW(\beta),\qquad
 \abs{h_\beta(x)}\le C(1+\norm x),\\
 \abs{h_\beta(x)-h_\beta(y)}
 \le C(1+\norm x+\norm y)\norm{x-y}.
 \end{gathered}
\end{equation}
The constants can be chosen uniformly over bounded $\beta$.
\end{lemma}
\begin{proof}
Work on $\bE$. The induced $f_0^h$ at least halves the norm, so for
$T=Q_\beta^h$ and $V_0(x)=1+\norm x$, $TV_0\le V_0/2+b_0$,
as in Step~1 of \cref{lem:unique}. On $V_0\le R$, all $T(x,\cdot)$
dominate a common measure of mass $\epsilon_R>0$ by the strictly
positive Gaussian density, keeping intermediate states in a fixed
ball. Both estimates are uniform for bounded $\beta$.

For $x\ne y$ set $d_a(x,y)=2+a[V_0(x)+V_0(y)]$, and $d_a(x,x)=0$.
If $s=V_0(x)+V_0(y)>R>4b_0$, any coupling after $h$ steps has
expected $d_a$ at most $2+a(s/2+2b_0)$, a uniform factor less than
one times $d_a(x,y)$ for fixed $a>0$. On $s\le R$, coupling the
common measure identically subtracts $2\epsilon_R$ from this bound,
so choosing $a$ small gives strict uniform contraction there too.
Consequently the seminorm $\sup_{x\ne y}\abs{g(x)-g(y)}/d_a(x,y)$
contracts geometrically under $T$.

Apply this to $Q_\beta^i g_\beta$, $0\le i<h$, which have uniform
linear growth, and integrate differences against $\mu_\beta$.
It follows that $\sum_{n\ge0}(Q_\beta^n g_\beta-\JW(\beta))$
converges with a geometric tail bounded by a constant times
$1+\norm x$. Its sum solves \eqref{eq:poisson}. The expectations
at each finite time are jointly continuous. The stationary mean is
continuous as the locally uniform limit of these expectations.
Finally Gaussian convolution of the sum has gradient bounded by
$C(1+\norm x)$ by differentiation of the density. The equation and
the Lipschitz bounds for $f_\beta,g_\beta$ give the difference bound.
\end{proof}

\begin{proof}[Proof of \cref{th:stationary}]
By \eqref{eq:tail} all powers of $\norm X$ are uniformly integrable
for bounded $\beta_N$. In every subsequential limit with
$\beta_N\to\beta$, stationarity passes to \eqref{eq:chain} against
bounded Lipschitz tests by \cref{lem:couple}, since \eqref{eq:w}
applies on every fixed scaled ball for large $N$. By \cref{lem:unique}
the limit is $\mu_\beta$. The same tightness and uniqueness argument
gives continuity in $\beta$ of the invariant law and all its moments.
The exception to $U=w_{\beta_N}(X)$ has probability $O(e^{-cN})$
and $\norm U\le1/t$. Hence \eqref{eq:slack} gives \eqref{eq:leadingW},
uniformly by subsequences.

Under \eqref{eq:rank}, stationarity gives
$\E g_\beta(X)-\JW(\beta)=\E[h_\beta(X')-Q_\beta h_\beta(X)]$.
On a WIP step satisfying \eqref{eq:w}, the conditional absolute
error in expectation is at most $Ct(1+\norm X)^2$ by
\cref{lem:couple,lem:poisson} and Cauchy--Schwarz. Elsewhere the
growth bound costs $O(1/t)$. This proves the $O(t^2)$ assertion.

For $\beta\ge0$, choosing $\nu_\ell$ gives coefficient
$D_j(\nu_j-\nu_\ell)\int(H\T x-\beta)_+\,\mu_\beta(\dd x)$.
For $\beta\le0$, choosing $\nu_j$ gives
$D_\ell(\nu_j-\nu_\ell)\int(\beta-H\T x)_+\,\mu_\beta(\dd x)$.
The coefficient is independent of the price by \eqref{eq:slack}
and passage to the limit along integer budgets with $\beta_N\to\beta$. From each start, $H\T X_{m+1}$ is a translate
of a nonconstant normal by Step~1 of \cref{lem:unique}, so both
signs have positive stationary probability. At a tie the same
price has zero slack locally for all small quota shifts, giving
the exponential estimate by \eqref{eq:tail}.
\end{proof}

\section{Optimal control of the fluctuations}\label{sec:control}

We now allow changes in every state. The optimal loss can be
analyzed even if WIP is unstable. Assume a singular fixed point
as in \cref{sec:chain} with $\nu_j>\nu_\ell$, and fix
$\nu\in(\nu_\ell,\nu_j)$ for which, writing $c=c(\nu)$,
\begin{equation}\label{eq:strict}
 c_*=\min_i c_i>0 .
\end{equation}
By full recurrence, \eqref{eq:strict} means that the threshold rule
is the unique optimal deterministic rule at this price. This is a
separate assumption, since \cref{def:index} permits indifference
above an index. It gives uniqueness in \eqref{eq:lp} at $q$ as well.
Every maximizing occupation has zero mean slack at $\nu$, so it uses
only the threshold actions and has state marginal $p$.
Also $D_j,D_\ell>0$ by \eqref{eq:slopes}, so
\eqref{eq:piece} and \eqref{eq:slack} apply without \eqref{eq:uniform}.

At $x\in E$ consider the Gaussian control problem with actions,
stage cost and transition
\begin{equation}\label{eq:actions}
 \sa_\beta(x)=\{u\in\R^d_+:s\T u=\beta-H\T x\},\qquad
 c\T u,\qquad X'=Ax+Bu+Z ,
\end{equation}
where $Z$ is fresh noise as in \eqref{eq:chain}. The componentwise
capacities in \eqref{eq:scaled} have disappeared. Let $\JO(\beta)$
denote the infimum over nonanticipating policies of the upper
Ces\`aro average of expected costs.

\begin{theorem}\label{th:control}
Under \eqref{eq:strict} at the cut specified above, $\JO$ is
Lipschitz, independent of the starting state and unchanged for lower
averages. There exists a convex Lipschitz $v=v_\beta$ on $E$, constant
on cosets of $\mathcal K$, with $v(0)=0$ and
\begin{equation}\label{eq:bellman}
 \JO(\beta)+v(x)=\min_{u\in\sa_\beta(x)}
       \{c\T u+\E v(Ax+Bu+Z)\}.
\end{equation}
Every measurable minimizing selector is average optimal. Uniformly
over bounded $\beta_N$ and all initial laws,
\begin{equation}\label{eq:opt}
 -Ct^2\le \lossO(\alpha_N)-t[\JO(\beta_N)-k_\nu(\beta_N)]
       \le C t^{1+\kappa},\qquad
 \kappa=\begin{cases}1&\text{under \eqref{eq:rank}},\\1/2&\text{otherwise}.\end{cases}
\end{equation}
The coefficient $\JO(\beta)-k_\nu(\beta)$ is strictly positive for
every finite $\beta$. In particular $\lossO(\alpha_N)=\Theta(t)$
on each bounded interval. Rounding a minimizing control near $p$ and using a return policy
away from $p$ yields a feasible policy satisfying the upper bound.
\end{theorem}

\subsection{A feasible allocation for returning to equilibrium}

We first construct a stable rule with a second use. It will allow
one Gaussian trajectory to follow another using only additional
nonnegative changes. The construction on the simplex specializes
the allocations in \cite[(13), Algorithm~1]{Yan} and
\cite[(15), Remark~1]{GA}.

For any $x\in E$ put
\begin{equation}\label{eq:return}
 \begin{aligned}
 \tau(x)&=\max_i(-x_i/p_i),& y(x)&=x+\tau(x)p,\\
 S&=(1-q)P^0+qP^1,& D(x)&=S\T y(x)-\tau(x)p .
 \end{aligned}
\end{equation}
The vector $y(x)$ is nonnegative with mass $\tau(x)$ and a zero
coordinate. At $m=p+x\in\Delta$, retain the fraction $1-\tau(x)$
of the threshold occupation and activate fraction $q$ in each
remaining state. The active proportions are
$(1-\tau(x))H_i p_i+q y_i(x)$ and the mean successor is $p+D(x)$.
On the whole space $E$ the nonnegative vector
$u_i^0(x)=\abs{q-H_i}y_i(x)$ satisfies
\begin{equation}\label{eq:track}
 s\T u^0(x)=-H\T x,\qquad Ax+Bu^0(x)=D(x),\qquad
 \norm{u^0(x)}\le C\norm x .
\end{equation}
These identities follow by applying the two rules to $y(x)$ and
using $Ap=p$.

The map $D$ is Lipschitz and positively homogeneous, and for some
integer $h_0\ge1$,
\begin{equation}\label{eq:contract}
 \norm{D^{h_0}(x)}\le\norm x/2\qquad (x\in E).
\end{equation}
Indeed $\norm x_1\le2\tau(x)\le C\norm x$ and $\tau(D(x))\le\tau(x)$.
At equality $y(D(x))=S\T y(x)$. For some $b$ we have $S^b>0$
entrywise since $P^0$ is primitive and $q<1$. Equality for $b$
consecutive steps at $\tau(x)=1$ would give $y(D^b(x))>0$ in every
coordinate. Compactness of $\{\tau=1\}$ therefore gives a strict
uniform decrease in $b$ steps. Iteration proves \eqref{eq:contract}.

For the actual population, add or remove total mass
$\abs{\alpha_N-q}$ in a fixed order within available capacities.
Round the active counts down, then raise as many distinct fractional
counts as needed to meet $K$. Each rounding error is at most one.
At each such step the scaled next state differs from $D(X)$ by the
sampling error and a shift of size $O(\abs{\beta_N}+t)$. Thus the
comparison in \eqref{eq:stochblock} holds over $h_0$ steps with
$D_n=\norm{X_n}$, a bounded shift for bounded $\beta_N$ and noise
of order one.

\subsection{The average-cost equation}\label{subsec:average}

We derive \eqref{eq:bellman} by discounting. Two bounds are needed
because controls in \eqref{eq:actions} are unbounded. The first
controls the variation in value with the initial state. The second
prevents a large action from paying for itself through a large
negative bias.

Let $V_\theta$ be the discounted value for costs with discount
$0<\theta<1$. Finite-horizon values with terminal zero are convex by
mixing trajectories under common innovations. They are constant on
cosets of $\mathcal K$, since a difference in $\mathcal K$ under
common actions does not affect feasibility and remains in
$\mathcal K$. To compare initial states $x,x'$, simulate the policy
from $x'$ and add $u^0(d_n)$ at each step from $x$, where $d_n$ is
the state difference. The same innovations can be used since each
past innovation is recovered from the observed transition and action.
By \eqref{eq:track}, $d_0=x-x'$ and $d_{n+1}=D(d_n)$. Thus
$\sum_n\norm{d_n}\le C\norm{x-x'}$ by \eqref{eq:contract}. The
additional cost is bounded by the same expression up to a constant.
Reversing the roles gives a common Lipschitz bound for all horizons
and discounts.

The feasible policy $u^0(X)+w_\beta(0)$ has bounded first moments of
states and controls from each fixed start, by comparing blocks with
\eqref{eq:contract}. Hence the increasing limit of the finite-horizon
values is finite for every $\theta$. It solves the discounted equation.
Indeed the costs are nonnegative, so \eqref{eq:strict} bounds the
minimizers on compact sets for fixed $\theta$ by comparison with this
policy. The common Lipschitz estimate gives locally uniform convergence
and a linear bound for passing expectations to the limit. Measurable
minimizers can be chosen by adding $\epsilon\norm u^2$ to the
objective and letting $\epsilon\downarrow0$. For fixed $\epsilon$
the minimizer is unique and continuous by local boundedness and
continuity of feasibility (add a coordinate of the required sign
to correct a small discrepancy). The limit is the minimum norm
minimizer. Iterating the equation under this selector bounds its
infinite cost by the increasing limit. This identifies the limit
with $V_\theta$.

Set $v_\theta=V_\theta-V_\theta(0)$ and
$\rho_\theta=(1-\theta)V_\theta(0)$. The comparison policy bounds
$\rho_\theta$ uniformly for bounded $\beta$, and
\begin{equation}\label{eq:disc}
 \rho_\theta+v_\theta(x)=\min_{u\in\sa_\beta(x)}
     \{c\T u+\theta\E v_\theta(Ax+Bu+Z)\}.
\end{equation}

\begin{lemma}\label{lem:bias}
For every $\epsilon>0$ there is $C_\epsilon<\infty$ such that
$v_\theta(x)\ge-C_\epsilon-\epsilon\norm x$. Every minimizer in
\eqref{eq:disc} has $\norm u_1\le C(1+\norm x)$. Both bounds are
uniform over $0<\theta<1$ and bounded $\beta$.
\end{lemma}
\begin{proof}
Follow a discounted optimizer from $x$ and put $r=\theta(1-\delta)$,
$0<\delta<1$. Multiplying \eqref{eq:disc} by $r^n$ and summing gives
\[
 v_\theta(x)=\sum_{n\ge0}r^n\E(c\T U_n-\rho_\theta)
   +\delta\theta\sum_{n\ge0}r^n\E v_\theta(X_{n+1}).
\]
All sums converge absolutely by \eqref{eq:strict}, finiteness of the
discounted cost and the convolution bound from the powers of $A$,
\[
 \sum_{n\ge0}r^n\E\norm{X_{n+1}}\le C_0\left(
 \norm x+\sum_{n\ge0}r^n\E\norm{U_n}_1+(1-r)^{-1}\right).
\]
Using $v_\theta(z)\ge-L_v\norm z$ with the common Lipschitz constant,
choose $\delta$ so $\delta L_v C_0<\min(c_*,\epsilon)$. The coefficient
of the control sum is now nonnegative and $1-r\ge\delta$.
This proves the lower bound. Apply it inside \eqref{eq:disc} with
$\epsilon\norm B<c_*/2$ and use $\abs{v_\theta(x)}\le L_v\norm x$
to bound the minimizers.
\end{proof}

Along a sequence $\theta\uparrow1$, compact convergence gives
$v_\theta\to v$ locally uniformly and $\rho_\theta\to\rho$.
\Cref{lem:bias} permits passage through the minimum and its bounds
persist. Thus \eqref{eq:bellman} holds with $\rho$ in place of
$\JO(\beta)$, with a measurable minimizer by the same regularization.
To identify $\rho$ and later control the finite policies, define for
$u\in\sa_\beta(x)$
\begin{equation}\label{eq:res}
 R_\beta(x,u)=c\T u+\E v(Ax+Bu+Z)-v(x)-\rho\ge0 .
\end{equation}
Take $\norm x_A=\sum_{n\ge0}\norm{A^nx}$, so
$\norm{Ax}_A\le r_A\norm x_A$ for some $r_A<1$. For small $a>0$
and large $b$ the Lipschitz function
$L(x)=v(x)+a\norm x_A+b$ is bounded above and below by positive
multiples of $1+\norm x$, by \cref{lem:bias}. With
$\norm B_{1\to A}=\sup_{\norm u_1=1}\norm{Bu}_A$,
\[
 \E L(Ax+Bu+Z)-L(x)\le \rho+a\E\norm Z_A+R_\beta(x,u)
  -a(1-r_A)\norm x_A-(c_*-a\norm B_{1\to A})\norm u_1 .
\]
Take $a$ small enough for the last coefficient in parentheses to
be positive. Comparing $L$ with its Gaussian average by Lipschitz
continuity, and using the lower bias bound also in \eqref{eq:res},
we obtain, for some $r_0<1$,
\begin{equation}\label{eq:drift}
 \begin{aligned}
 L(Ax+Bu)&\le r_0 L(x)+C+R_\beta(x,u),\\
 \norm u_1&\le C(1+\norm x+R_\beta(x,u)).
 \end{aligned}
\end{equation}
All constants are uniform on compact sets of $\beta$.

For any minimizing selector the residual vanishes. Thus first
moments stay bounded and summation of the equation gives average
cost $\rho$. For arbitrary policies, along any sequence of horizons
$n$ with bounded average cost, \eqref{eq:strict} and stability of $A$
give $\sum_{i=0}^n\E\norm{X_i}=O(n)$. For some
$m\in[n-\lceil\sqrt n\rceil,n]$, $\E\norm{X_m}=O(\sqrt n)$.
Sum the Bellman inequality to $m$ and use nonnegativity thereafter
to obtain a lower average at least $\rho$. Hence $\rho=\JO(\beta)$.
Finally, to track a trajectory at $\beta$ from the same start at
$\beta'$, add $u^0(d_n)+w_{\beta'-\beta}(0)$ to its controls.
Now $d_{n+1}=D(d_n)+Bw_{\beta'-\beta}(0)$, so
$\sup_n\norm{d_n}\le C\abs{\beta'-\beta}$ by \eqref{eq:contract}
and Lipschitz continuity over each block. Comparison in both
directions proves Lipschitz continuity of $\JO$.

\subsection{Feasibility and accuracy for integer budgets}

We prove \eqref{eq:opt} by comparing the Bellman equation with
\eqref{eq:scaled}. In any stationary finite occupation,
\begin{equation}\label{eq:first}
 \E\norm X\le C(1+\E\norm U_1),
\end{equation}
by iteration, stability of $A$ and bounded first noise moments.
Stationarity here needs only equal present and next state marginals.
Any such occupation can be realized by conditioning its action on
the current counts.

\textbf{Lower bound.}
For $m=Ax+Bu$ let $\xi_N^0$ denote the part of the noise from
unchanged arms. The rest is independent and centered conditionally
on the allocation. By convexity of $v$, then \cref{lem:couple},
\[
 \E v(m+\xi_N)\ge\E v(m+\xi_N^0)
   \ge\E v(m+Z)-Ct(1+\norm x+\norm u).
\]
Averaging \eqref{eq:res} gives
$\JO(\beta)\le\E[c\T U]+Ct(1+\E\norm X+\E\norm U)$.
By \eqref{eq:first} and $c\T U\ge c_*\norm U_1$, and since $\JO$
is bounded on the interval in question,
$\E[c\T U]\ge\JO(\beta)-O(t)$. Apply \eqref{eq:slack}.

\textbf{Rounded actions and return blocks.}
At a decision epoch with $\norm X\le r/t$, use any minimizing
$u$ in \eqref{eq:bellman}. Round $u/t$ to counts with the same
signed sum, an integer by \eqref{eq:scaled}. First take floors.
Then raise distinct fractional entries of the sign needed to
absorb the remaining signed integer. Their fractional parts sum
to at least the magnitude required, so this is possible. The
resulting $U$ differs from $u$ by at most $t$ per coordinate and
has support contained in that of $u$. Full support of $p$ and
\eqref{eq:drift} ensure feasibility for sufficiently small fixed
$r>0$ and large $N$, since $t\norm u\le C(t+r)$ and $M_i\ge p_i-r$.
Decide again one step later. From $\norm X>r/t$, apply the return
policy of \eqref{eq:return} for a fixed multiple of $h_0$ steps
before the next decision.

At consecutive decisions,
\begin{equation}\label{eq:epochs}
 L(X_{\rm next})\le r_1 L(X)+Y,\qquad
 \E[\exp(c_0 Y^2)\mid X]\le C
\end{equation}
with some $0<r_1<1$, $c_0>0$ and $Y\ge0$. For a rounded step,
use \eqref{eq:drift} at the minimizing action, Lipschitz continuity
of $L$, and the conditional Hoeffding bound. In a return block
choose the multiple of $h_0$ so that repeated halving in
\eqref{eq:contract} absorbs the comparison constants between
$L(X)$ and $1+\norm X$. The bounded shifts and noises over this
fixed block have the required moment bound.

The decision chain is finite for fixed choices of actions.
Iteration of \eqref{eq:epochs} as in \eqref{eq:stochblock} gives
uniform Gaussian tails in each invariant law, hence probability
$O(e^{-c_0' N})$ of starting a return block. For ordinary time
attach the remaining block length to the state. In any invariant
law, the normalized flows at decisions are invariant for the
decision chain, by following each outgoing flow to the next
decision. The ordinary time fraction in return blocks is at most
their fixed length times the fraction of decisions starting them.
Since $\norm X+\norm U=O(1/t)$ everywhere, all stationary moments
are bounded uniformly and the return steps have exponentially
small total contribution to any fixed moment.

On rounded steps the error in \eqref{eq:bellman} with actual cost
and next-state expectation is at most
$Ct^\kappa(1+\norm X)$ by \cref{lem:couple} and the Lipschitz
bounds. On return steps it is $O(1/t)$. Averaging telescopes
$v$ and bounds the scaled cost by $\JO(\beta)+O(t^\kappa)$ from
every start. This gives the upper bound in \eqref{eq:opt}.

\subsection{An unavoidable loss under the hard constraint}

At nonzero $\beta$, some changes are free at the relevant endpoint
price. Positivity requires ruling out stationary policies that use
only such changes.

\begin{proof}[Completion of the proof of \cref{th:control}]
Fix $\beta$, set $\sigma=1$ if $\beta\ge0$ and $-1$ otherwise,
and let $\nu_e$ be $\nu_\ell$ for $\sigma=1$ and $\nu_j$ for
$\sigma=-1$. The coefficient in \eqref{eq:opt} is nonnegative by
taking integer budgets with $\beta_N\to\beta$. Suppose it is zero.
For these budgets take stationary occupations of optimal finite
policies. By \eqref{eq:slack}, \eqref{eq:opt}, \eqref{eq:strict}
and \eqref{eq:first}, their scaled first moments are bounded.
The occupations are tight. Any weak limit has finite first moments,
satisfies \eqref{eq:actions} and has equal current and next state
marginals by \cref{lem:couple}. At price $\nu_e$,
$k_{\nu_e}(\beta_N)\to0$, so by \eqref{eq:slack} and lower
semicontinuity
\[
 0\le\E[c(\nu_e)\T U]\le
 \liminf_{N\to\infty}\big[\lossO(\alpha_N)/t+k_{\nu_e}(\beta_N)\big]=0
\]
along the convergent subsequence. Conditioning $U$ on $X$ gives a stationary process
using only changes with $c_i(\nu_e)=0$.

By \eqref{eq:slope} and strictness, $\sigma\gamma_i>0$ for each
such change. On $E$ put $\psi=H\T(I-A)^{-1}$ and $z_n=\sigma\psi X_n$.
For some $a_0>0$ the budget and transition imply
\begin{equation}\label{eq:driftup}
 z_{n+1}=z_n-\abs\beta+\sigma\gamma\T U_n+\sigma\psi Z_{n+1},
 \qquad \sigma\gamma\T U_n\ge a_0\norm{U_n}_1 .
\end{equation}
Here $\psi\Gamma\psi\T>0$. Indeed any extension of $\psi$ to
$\R^d$ satisfies $\psi(I-A)=H\T-q\1\T$ by evaluation on $E$ and
at $p$. If the variance vanished, $\psi$ would be constant on the
successors of each state under $P$, so $\psi_k-\psi_i=q-H_i$
on every edge $i\to k$. Every return length $n$ would satisfy
$nq\in\mathbb Z$, impossible by aperiodicity and $0<q<1$.
Consequently $z_n$ has unbounded upper support in stationarity.

By Cayley--Hamilton, $\psi$ on $E$ is a linear combination of
$H\T A^i$, $0\le i<d$. Substituting
$H\T X_{n+i}=\beta-s\T U_{n+i}$ after iterating the transition gives
\[
 \abs{z_n}\le C\left(\abs\beta+
 \sum_{i=0}^{d-1}(\norm{U_{n+i}}_1+\norm{Z_{n+i+1}})\right).
\]
Sum \eqref{eq:driftup} over $d$ steps and condition on $X_n$.
For some $c_1>0$,
$\E[z_{n+d}\mid X_n]\ge z_n+c_1\abs{z_n}-C_1
\ge(1+c_1)z_n-C_1$. Conditional on the positive probability event
$z_0>(C_1+1)/c_1$, the expectations of $z_{nd}$ therefore diverge
by iteration of the Markov transition. Yet for this event $D$,
$\abs{\E[z_{nd}\mid D]}\le\E\abs{z_0}/\Prob(D)$ by stationarity.
Continuity gives uniform positivity on compact intervals.
\end{proof}

\section{How much can another policy gain?}\label{sec:examples}

The two leading losses contain the same correction for the slope of
the relaxation. Their difference can be tested using a single
Bellman equation. We apply the test first to the data motivating the
conjecture and then to a family for which we can also decide exact
optimality.

\subsection{A deterministic test for a positive leading gap}

Assume \eqref{eq:uniform} and \eqref{eq:strict} at a singular cut
with $\nu_j>\nu_\ell$. By \cref{th:stationary,th:control},
\begin{equation}\label{eq:gap}
 \gap(\alpha_N)=t[\JW(\beta_N)-\JO(\beta_N)]+o(t).
\end{equation}
The error is uniform for bounded $\beta_N$ and is $O(t^2)$ under
\eqref{eq:rank}. By stationarity and \eqref{eq:res} the coefficient satisfies
\begin{equation}\label{eq:equal}
 \JW(\beta)-\JO(\beta)=\int R_\beta(x,w_\beta(x))\,\mu_\beta(\dd x).
\end{equation}
Under \eqref{eq:rank} it vanishes
if and only if $w_\beta(x)$ minimizes \eqref{eq:bellman} for every
$x\in E$. Indeed the residual is continuous, nonnegative and depends
only on $\Pi x$, and the projected invariant law has full support
by positivity of the Gaussian density.

To rule out equality for every $\beta$ at once, consider the cost
along the deterministic trajectory at $\beta=0$,
\[
 D_{\rm W}(x)=\sum_{n\ge0}c\T w_0(f_0^n(x)).
\]
It is finite since $\norm{f_0^h(x)}\le\norm x/2$ by Step~1 of
\cref{lem:unique} and $w_0,f_0$ are Lipschitz and vanish at zero.

\begin{proposition}\label{prop:ray}
Under the assumptions of \eqref{eq:gap} and \eqref{eq:rank}, if
for some $x\in E$ and $u\in\sa_0(x)$
\begin{equation}\label{eq:ray}
 c\T u+D_{\rm W}(Ax+Bu)<D_{\rm W}(x),
\end{equation}
then $\JW(\beta)>\JO(\beta)$ at every finite $\beta$ and
$\gap(\alpha_N)=\Theta(t)$ on every bounded interval of $\beta_N$.
\end{proposition}
\begin{proof}
If equality held at some $\beta$, WIP would minimize
\eqref{eq:bellman} everywhere. By convexity, $v(0)=0$ and Lipschitz
continuity, $v^\infty(x)=\lim_{a\to\infty}v(ax)/a$ exists.
Divide the equation at $ax$ by $a$ and pass to the limit.
Bounded shifts and integrable noise disappear by Lipschitz continuity,
giving $v^\infty(x)=c\T w_0(x)+v^\infty(f_0(x))$. Iteration gives
$v^\infty=D_{\rm W}$. Applying the Bellman inequality at $ax$ with the feasible control
$au+w_\beta(0)$ gives $D_{\rm W}(x)\le c\T u+D_{\rm W}(Ax+Bu)$. The order assertion
follows by continuity and compactness.
\end{proof}

In this test one may compute the costs at either endpoint price.
Indeed for $\psi=H\T(I-A)^{-1}$, \eqref{eq:slope} yields
\begin{equation}\label{eq:price}
 \gamma\T u=\beta+\psi(Ax+Bu-x)\qquad(u\in\sa_\beta(x)).
\end{equation}
For the two paths in \eqref{eq:ray}, a price change adds the same
telescoping sum since both paths tend to zero.

\subsection{The three-state data of Gast, Gaujal and Yan}\label{sec:data}

The location of the cut matters when the quota is held fixed as
$N$ grows. Read the decimals in \cite[Appendix~E.1]{GGYpre} as
exact rational numbers,
\begin{equation}\label{eq:print}
 \begin{aligned}
 10^8P^0&=\begin{pmatrix}
 30368587&25184515&44446898\\
 40839084&41334941&17825975\\
 66146205&18408290&15445505
 \end{pmatrix},\\
 10^8P^1&=\begin{pmatrix}
 23763148&42381178&33855674\\
 54401527&27028947&18569526\\
 6938943&38776507&54284550
 \end{pmatrix},\\
 r^0&=0,\qquad 10^8 r^1=(99663977,22770951,17300611)\T .
 \end{aligned}
\end{equation}
Activating only state $1$ gives the equilibrium activity
\begin{equation}\label{eq:quota}
 q=\frac{1544082906852485}{3860207940394447}=0.3999999302355\ldots .
\end{equation}
For the printed entries at fixed $\alpha_N=2/5$ ($5\mid N$), the
distance from the cut in units of $N^{-1/2}$ is
$\beta_N=(2/5-q)\sqrt N\approx 6.97645\cdot10^{-8}\sqrt N$.
It grows without bound but reaches unit size only near
$N=2.05\cdot10^{14}$. This gives no estimate of the exponential
rate constant.

For comparison, transfer $4039579407/15414669800000000$ from entry
$(1,3)$ to $(1,1)$ in $P^1$. This defines a second calibration with
$q=2/5$ exactly. No assumption about unrounded source data is needed.

\begin{proposition}\label{prop:data}
At each calibration's own cut, all three quantities in \eqref{eq:gaps}
are $\Theta(N^{-1/2})$ uniformly over bounded $\beta_N$.
For \eqref{eq:print} at fixed $\alpha_N=2/5$ all three are
$O(e^{-c_0N})$ for some $c_0>0$.
\end{proposition}
\begin{proof}
We give the rational checks for both calibrations. For the rule
activating the first $k$ states, write $P_k,r_k,H_k$ for its matrix,
rewards and indicator. Put $Z_k=(I-P_k+\1\1\T)^{-1}$.
The invariant column is $Z_k\T\1$. Indeed this vector has mass one
and satisfies balance by multiplication. For the same reason
$Z_k(r_k-\nu H_k)$ solves the charged Poisson equation. The active
advantages are $a_k-\nu b_k'$ with
\begin{equation}\label{eq:advantages}
 a_k=r^1-r^0+(P^1-P^0)Z_k r_k,\qquad
 b_k'=\1+(P^1-P^0)Z_k H_k.
\end{equation}
Substitution gives $b_k'>0$ componentwise. The componentwise ratios
$a_k/b_k'$ lie in the following intervals, with $t_i$ denoting the
$i$th ratio for $k=i-1$,
\[
\begin{array}{c|ccc}
 k&1&2&3\\\hline
 0&t_1&(0.22,0.23)&(0.17,0.18)\\
 1&t_1&t_2&(-0.48,-0.46)\\
 2&(0.87,0.89)&t_2&t_3\\
 3&(1.01,1.02)&(0.29,0.30)&t_3
\end{array}
\]
where $t_1=0.99663977$, $0.3110<t_2<0.3111$ and
$-0.3282<t_3<-0.3280$. These signs certify the successive prefixes
as uniquely optimal on the open price intervals, with indices $t_i$.
The exact rational values for these checks and the trajectory bounds
below are included in the supplementary data.
The first and second prefix activities are the stated $q$ and a
number exceeding $0.75$, respectively. For \eqref{eq:print} at $2/5$,
interpolating the two occupations gives a regular WIP fixed point
with state $2$ partially active.

On a region with marginal state $k+1$ the derivative of $F_\alpha$
is the transpose of $P_k-H_k(P^1-P^0)_{k+1,\cdot}$. Half the
largest $\ell^1$ distance between rows bounds its $\ell^1$ norm on
$E$ by separating positive and negative parts. The maximum over
the three regions is $111891/200000$ for \eqref{eq:print} and is
less than $0.56$ in both cases. Subdivision of line segments proves
global contraction, giving the regular assertion by \cref{th:uniform}.

At each cut use price $(t_1+t_2)/2$. From $x_0=(-1,0,1)\T$ iterate
$x_{n+1}=Ax_n+Bu_n$ under $u_n=w_0(x_n)$, and compare with
$u_0=(0,1/2,1/2)\T$ followed by the same rule. For both
calibrations three steps give
\[
\begin{array}{c|ccc|c}
 & (x_1)_1 &(x_2)_1 &(x_3)_1 &\sum_{n=0}^2 c\T u_n\\\hline
 \mathrm{WIP}&(0.559,0.560)&(-0.104,-0.103)&(0.070,0.071)&>0.6003\\
 \mathrm{split}&(0.195,0.196)&(-0.017,-0.016)&(0.018,0.019)&<0.576
\end{array}
\]
For the split, $\norm{x_3}_1<0.0366$ and $\max(c_1,c_2)<0.3845$.
Since $\abs{H\T x}\le\norm x_1/2$ on $E$, the remaining cost is
at most $0.3845\cdot0.0366/[2(1-0.56)]<0.0161$. Thus
\eqref{eq:ray} holds. Positivity of the rows implies \eqref{eq:rank}.
Apply \cref{prop:ray,th:control,th:stationary}.
\end{proof}
\subsection{An exact boundary for optimality at every population size}

A change of priority may prevent several future surpluses. In the
following family their cumulative value gives an exact threshold.
Let
\[
 a=2/5,\qquad a<\lambda<13/10,\qquad
 d_0=\lambda-a,\qquad 0<\chi\le1.
\]
For the row $R(u)=(u,(1-u)/4,3(1-u)/4)$, take passive rows
$R(1/5),R(1/10),R(23/30)$ in that order. Only row $2$ changes
under activation, to $R(1/10+d_0)$. Take $r^0=0$ and
$r^1=(1,-d_0/(1+a),-\chi)\T$.

State $1$ will be called high. After one step the low states have
the prescribed split in mean, and the passive probability of entering
the high state from this split is $3/5$. A change in high mass then
has multiplier $-a$ under passive dynamics. With state $2$ passive
and states $1,3$ maximizing immediate charged reward, the advantage
of activating $2$ is
\[
 -d_0/(1+a)-\nu+
 \frac{d_0}{1+a}\left[(1-\nu)_+-\tfrac34(-\chi-\nu)_+\right].
\]
Indeed the row change adds $d_0$ to the next high mass and the
subsequent effects sum with ratio $-a$. When only state $2$ changes
action, the change in average charged reward equals this advantage
times the new stationary mass of state $2$, by the single-row
calculation in \cref{subsec:gain}. This mass is positive, and the
advantage decreases strictly through zero at price zero. Hence the indices are
$1,0,-\chi$, and the first cut has $q=3/7$ from $q=3/5-aq$.
After the first deterministic step, the shortage $z=q-m_1$
satisfies $z'=-az-d_0\min(z_+,m_2)$. Signs alternate and the
two-step factor in absolute value is at most $a\lambda<1$.
Thus \eqref{eq:uniform} holds. Positivity and the strict price
comparisons give \eqref{eq:rank} and \eqref{eq:strict}.

\begin{theorem}\label{th:family}
In this family WIP is optimal for every $N$ and integer $0<K<N$
if and only if
\begin{equation}\label{eq:family}
 \chi\ge\frac{\lambda-a}{1-a\lambda}.
\end{equation}
If \eqref{eq:family} fails, $\gap(\alpha_N)=\Theta(N^{-1/2})$
uniformly for bounded $\beta_N$.
\end{theorem}
\begin{proof}
\textbf{Sufficiency.}
At price zero the total slack is the number of passive high arms
plus $\chi$ times the number activated in state $3$. Comparisons
of average slack reverse comparisons of reward by telescoping
\eqref{eq:arm}, at any budget. Given the high count $n$ and past
actions and states, the number $B_2$ in state $2$ has law
$\mathrm{Bin}(N-n,1/4)$ after the first transition. WIP uses
$L=\min(B_2,(K-n)_+)$ activations in state $2$ and pays
$(n-K)_++\chi((K-n)_+-L)$. Let $g(n)$ be this expected slack and
$Q$ the transition on $n$ before observing the split. Define
\[
 L_+=\frac{1+a\chi}{1-a^2},\qquad L_-=\frac{\chi+a}{1-a^2}.
\]
Then $L_-= \chi+aL_+$, $L_+=1+aL_-$ and $L_-\le L_+$.
Condition \eqref{eq:family} is equivalent to $d_0L_+\le\chi$ and
implies $\lambda\le1$.

Suppose consecutive differences of $f$ are in $[-L_-,L_+]$.
Changing one independent Bernoulli success probability by $b\ge0$
changes the expectation of $f$ of the total by $b$ times an expected
consecutive difference, by conditioning on the other trials.
To pass from $n$ to $n-1$ replace one high arm by a fresh low arm
and retain the existing state-$2$ activations. Before any further
activation change, its marginal probability rises from $1/5$ to
$3/5$, independently of the old split and other draws. For $n>K$
this is the whole change to the transition. Thus the difference
$(g+Qf)(n)-(g+Qf)(n-1)$ lies in $[1-aL_+,1+aL_-]$.

For $n\le K$ the number of state-$2$ activations rises by at most
one. If $p_+$ is the probability of this increase, the expected
slack rises by $\chi(1-p_+)$. Conditional on a split with an
increase one more probability rises by $d_0$. The same consecutive
difference therefore lies in
\[
 [ -\chi(1-p_+)-(a+d_0p_+)L_+,\ 
   -\chi(1-p_+)+(a+d_0p_+)L_- ] .
\]
Both intervals lie in $[-L_-,L_+]$ by the identities for $L_\pm$,
$d_0L_+\le\chi$ and $a+d_0\le1$.

After observing the split, a competitor has nonnegative extra counts
$e_1,e_3$ of passive high arms and activations in state $3$ relative
to WIP, since WIP fills states $1,2$ first. Its state-$2$ count of
activations changes by $e_1-e_3$. Its expected next $f$ can decrease
by at most $d_0(L_-e_1+L_+e_3)\le e_1+\chi e_3$.
Thus WIP minimizes immediate slack plus expected next $f$ for every
split. Starting with zero terminal cost, induction proves optimality
for total slack at every finite horizon, even for an arbitrary
initial split. Passage to average reward gives sufficiency.

\textbf{Necessity.}
Start the deterministic recursion of \cref{prop:ray} at
$x=(-z,z/4,3z/4)\T$ with shortage $z>0$. WIP gives successive shortages $-\lambda z,a\lambda z$,
so the cumulative slack at price zero is $\lambda z/(1-a\lambda)$.
Assign $w\in(0,z)$ of the initial shortage to state $3$ instead of
state $2$, then revert to WIP. The next shortage is
$-\lambda z+d_0w<0$, and the change in cumulative cost is
$\chi w-d_0w/(1-a\lambda)$. If \eqref{eq:family} fails this is
negative. By \eqref{eq:price} and \cref{prop:ray} the gap has
the stated order, excluding optimality for all budgets.
\end{proof}

\section{The loss through order \texorpdfstring{$1/N$}{1/N}}\label{sec:second}

If the leading terms in \eqref{eq:gap} cancel, the gain might be a
positive multiple of $1/N$ or smaller. We determine the coefficient
by accounting for two effects on the next transition, the change in
covariance with the allocation and the skewness of individual draws.
Several allocations can give the same first-order cost. Their effects
on later covariances must also be compared.

Throughout this section assume \eqref{eq:rank} at the singular cut.
For WIP we assume uniform attraction \eqref{eq:uniform} and take
any price in $[\nu_\ell,\nu_j]$. For the optimum we require
$\nu_j>\nu_\ell$ and an interior price satisfying \eqref{eq:strict},
with no attraction assumption. In comparisons we impose both sets
of hypotheses and use the same strict interior price for both costs.
Write $c=c(\nu)$ for the chosen price.

\subsection{The one-step correction and the two coefficients}

Let $T_i^a$ be the third centered moment tensor of a categorical
draw with probabilities $\pi_i^a$. With $C_i^a$ as in
\cref{sec:chain}, set
\begin{equation}\label{eq:mom}
 \dot\Gamma(x,u)=\sum_i x_i C_i^{H_i}
       +\sum_i u_i(C_i^{1-H_i}-C_i^{H_i}),\qquad
 T=\sum_i p_i T_i^{H_i}.
\end{equation}
The conditional covariance of $\xi_N$ is $\Gamma+t\dot\Gamma(x,u)$.
For a function $h$ of at most polynomial growth put
$\mathcal H_h(m)=\E h(m+Z)$. Take $h=h_\beta$ from \cref{lem:poisson}
for WIP and $h=v_\beta$ from \cref{th:control} for the optimum.
Both are functions of $\Pi x$, so their Gaussian convolutions are
smooth by \eqref{eq:rank}. Define, with $m=Ax+Bu$,
\begin{equation}\label{eq:T}
 \mathcal T_h(x,u)=\tfrac12\dot\Gamma(x,u):D^2\mathcal H_h(m)
                  +\tfrac16 T:D^3\mathcal H_h(m).
\end{equation}
The colon contracts all tensor indices on $E$. Derivatives vanish
if any argument lies in $\mathcal K$. For $P_N h(x,u)=\E h(m+\xi_N)$
conditionally on the allocation, \cref{sec:lattice} proves
\begin{equation}\label{eq:edge}
 P_N h(x,u)=\mathcal H_h(m)+t\mathcal T_h(x,u)
              +O(t^2\Lambda^b),\qquad \Lambda=1+\norm x+\norm u
\end{equation}
for all feasible pairs and a fixed exponent $b$. In particular the
kinks in the biases do not produce a first-order lattice term.

For WIP the coefficient is an invariant mean,
\begin{equation}\label{eq:SW}
 \SW(\beta)=\int\mathcal T_{h_\beta}(x,w_\beta(x))\,\mu_\beta(\dd x).
\end{equation}
For the optimum let $\mathcal P_\beta$ consist of laws of $(X,U)$
with finite first moments, $U$ minimizing \eqref{eq:bellman} at $X$
almost surely and $AX+BU+Z$ distributed as $X$ for independent $Z$.
Define
\begin{equation}\label{eq:SO}
 \SO(\beta)=\min_{\lambda\in\mathcal P_\beta}
           \int\mathcal T_{v_\beta}(x,u)\,\lambda(\dd x,\dd u).
\end{equation}
We will reduce this minimum to one linear program at each projected
state.

\begin{theorem}\label{th:second}
Under the respective hypotheses of this section, $\SW$ and $\SO$
are well defined and continuous. For $i\in\{\mathrm W,*\}$, uniformly
for bounded $\beta_N$ and all initial laws,
\begin{equation}\label{eq:two}
 L_N^i(\alpha_N)=
 t[J_i(\beta_N)-k_\nu(\beta_N)]+t^2 S_i(\beta_N)+O(t^{2+\delta_i}),
 \qquad t=N^{-1/2},
\end{equation}
where $\delta_{\rm W}=1$ and $0<\delta_*\le1$ can depend on the
arm and the bounded interval. The optimal expansion is attained by
minimizing \eqref{eq:linear} and using the rounding and return
policy of \cref{sec:control}.

If $\JW(\beta)=\JO(\beta)$ at a given $\beta$, then
$\SW(\beta)\ge\SO(\beta)$. In this case $\SW(\beta)=\SO(\beta)$
whenever the only zero-slack change at $\nu_i$ is in state $i$
for each $i\in\{j,\ell\}$.
\end{theorem}

\subsection{The projected mean under optimal controls}

We first show why the projected Gaussian system requires no further
control once the first cost is minimized. Write $y=\Pi x$ and
$\mathcal M(y)$ for the set of minimizers in \eqref{eq:bellman}.
Dependence on $\beta$ is implicit.

\begin{lemma}\label{lem:proj}
All $u\in\mathcal M(y)$ have the same $c\T u=r(y)$ and
$\Pi(Ax+Bu)=F(y)$. The normalized bias obtained by discounting is
unique, and $v,r,F$ depend continuously on state and $\beta$.
The recursion
\begin{equation}\label{eq:projected}
 Y'=F(Y)+\Pi Z
\end{equation}
has a unique invariant probability $\pi$, with full support on
$\bE$ and Gaussian tails uniform for bounded $\beta$. The law and
all its moments depend continuously on $\beta$.
\end{lemma}
\begin{proof}
We prove strict convexity after smoothing and then use stationarity
to identify the bias.

\textbf{Step 1. Strict convexity on the quotient.}
By convexity, Lipschitz continuity and $v(0)=0$, the recession
function $v^\infty(x)=\lim_{a\to\infty}v(ax)/a$ exists and is finite.
It is nonnegative by \cref{lem:bias}. If $v^\infty(x)=0$, divide \eqref{eq:bellman}
at $ax$ by $a$ and take a subsequence as $a\to\infty$ on which the
minimizers divided by $a$ converge to $u$, possible by
\eqref{eq:drift}. Lipschitz continuity gives
\[
 0=c\T u+v^\infty(Ax+Bu),\qquad s\T u=-H\T x .
\]
Thus $u=0$, $H\T x=0$ and $v^\infty(Ax)=0$. Iterating gives
$x\in\mathcal K$. Midpoint equality for $\mathcal H_v$ along a
nontrivial segment on the quotient would imply equality for $v$
on every translate of that segment by convexity, continuity and
positivity of the density. Then $v$ would be affine on each line
in that direction, contradicting positivity of both opposite
recession values. Strict convexity at the midpoint of two distinct
projected means now excludes such a pair for minimizers.
Equation \eqref{eq:bellman} then gives their common cost.

\textbf{Step 2. Invariance and uniqueness.}
At fixed $\beta$ take $y_n\to y$ and choose lifts $x_n\to x$ in
$\mathcal K^\perp\cap E$. Minimizers at $x_n$ are bounded by
\eqref{eq:drift} and every limit point minimizes at $x$ by continuity
in \eqref{eq:bellman}. Hence $F,r$ are continuous. The drift
proof of \eqref{eq:drift} works on $\bE$ since the induced $A$ is
stable and the lower bias bound holds on linear lifts. Thus the
continuous transition \eqref{eq:projected} has an invariant law
with the stated tails by the iteration and averaging argument of
\cref{lem:unique}. The positive density gives full support and
uniqueness by a common component on compact sets.

For another normalized discount limit at the same $\beta$, evaluate
its Bellman inequality on minimizers of the first. The slack depends
on their actions only through $F,r$, so it is continuous in $y$.
Its integral against $\pi$ is zero. Hence the slack vanishes
everywhere, and the bias difference $w$ is harmonic for
\eqref{eq:projected}. In stationarity harmonicity gives
$\E(w(Y')-w(Y))^2=0$ by the second moment bound. Positivity of
the density and continuity give constancy, so $w=0$.

\textbf{Step 3. Varying $\beta$.}
The uniform Lipschitz and growth bounds give subsequential compact
convergence of normalized biases when $\beta_n\to\beta$. The limit
solves \eqref{eq:bellman} by boundedness of minimizers on compact
sets, continuity of $\JO$ and feasibility under small corrections.
The same harmonicity argument identifies it with $v_\beta$.
Taking limits of minimizing actions gives joint continuity of $r,F$.
Uniform tails, stationarity and uniqueness then give continuity of
$\pi$ and its moments.
\end{proof}

In particular the minimizing sets are compact polytopes with a
fixed constraint matrix,
\begin{subequations}
\begin{equation}\label{eq:poly}
 \mathcal M(y)=\{u\ge0:s\T u=\beta-H\T x,\ 
           \Pi Bu=F(y)-\Pi Ax,\ c\T u=r(y)\}.
\end{equation}
For a fixed matrix $D$ and any $b$ with $\{u\ge0:Du=b\}\ne\varnothing$,
\begin{equation}\label{eq:distance}
 \dist(w,\{u\ge0:Du=b\})\le C_D\norm{Dw-b}\qquad(w\ge0).
\end{equation}
\end{subequations}
Otherwise take nearest points $u_n$ along a violating sequence with ratios tending
to infinity. Pass to a subsequence with fixed zero coordinates of
$u_n$ and $(w_n-u_n)/\norm{w_n-u_n}\to z$. Then $Dz=0$ and $z$
is nonnegative on the zero coordinates. For each $n$,
$u_n+\epsilon z$ is feasible for small enough $\epsilon>0$.
Nearest-point optimality gives $(w_n-u_n)\T z\le0$, a contradiction.
Applying \eqref{eq:distance} in both directions to \eqref{eq:poly}
proves continuity of $\mathcal M$
in Hausdorff distance in $(y,\beta)$.

\subsection{A linear program for the second term}

All minimizing actions at $y=\Pi x$ give the same projected mean
$F(y)=\Pi(Ax+Bu)$. They may give different full means $Ax+Bu$,
and a difference invisible to the budget can affect later covariances.
For the optimum let $Q$ be the kernel in \eqref{eq:projected}.
On $\mathcal M(y)$ write \eqref{eq:T} as
\begin{equation}\label{eq:affine}
 \mathcal T_h(x,u)=a(y)x+d(y)\T u+e(y).
\end{equation}
Here $a,d$ are the coefficients from $\dot\Gamma$ and $e$ is the
third-moment term, with derivatives evaluated at projected mean
$F(y)$. They are bounded and continuous for $h=v$, since every
positive-order derivative of $\mathcal H_v$ is bounded by
differentiating the density after subtracting $v(m)$.
For WIP the same notation will mean $h=h_\beta$,
$\mathcal M(y)=\{w_\beta(x)\}$, $F(y)=\Pi f_\beta(x)$, $Q$ the
corresponding projected kernel and $\pi$ the projection of
$\mu_\beta$. In that case $a,d,e$ grow at most linearly by
\cref{lem:poisson}.

In both cases the row $a(y)\in E^*$ in \eqref{eq:affine} acts on the full
fluctuation $x\in E$. To account for the effect of $Bu$ on later values of
$a(Y)X$, set
\begin{equation}\label{eq:B0}
 B_0(y)=\sum_{n\ge0}(Q^n a)(y)(A^n|_E)\in E^*,\qquad
 d_0(y)\T=d(y)\T+(QB_0)(y)B .
\end{equation}
For computation in $\R^d$, replace any row representative $\tilde a(y)$ by
$\tilde a(y)(I-p\1\T)$ before summing. The projection fixes $E$
pointwise and sends the stationary vector $p$ to zero.
The series converges locally uniformly, by summability of the
powers of $A$ on $E$ and $\E_y\norm{Y_n}\le C(1+\norm y)$ from the
respective drift estimates. It is bounded for the optimum and of
at most linear growth for WIP. In any stationary law under these
choices, $B_0=a+(QB_0)A$ gives
\begin{align*}
 \E[a(Y)X]
 &=\E[B_0(Y)X-(QB_0)(Y)AX]\\
 &=\E[B_0(Y')(BU+Z)] .
\end{align*}
Thus the desired coefficient in either case is
\begin{equation}\label{eq:linear}
 \begin{aligned}
 S&=\int g(y)\,\pi(\dd y),\\
 g(y)&=e(y)+\E[B_0(F(y)+\Pi Z)Z]
                 +\min_{u\in\mathcal M(y)}d_0(y)\T u .
 \end{aligned}
\end{equation}

For example, in \cref{subsec:exchange} the two competing changes
satisfy $(QB_0)(y)(b_2-b_4)=0$, so only their immediate variance
effects distinguish their costs in \eqref{eq:linear}.

For attainment in \eqref{eq:SO}, choose a measurable minimizer of
\eqref{eq:linear} by quadratic regularization as in
\cref{sec:control}. Use a two-sided stationary version of
\eqref{eq:projected} with this action $U_n$ and fresh full
innovations $Z_{n+1}$, given by the consistent stationary
finite-dimensional laws. Set
\[
 X_n=\sum_{k\ge0}A^k(BU_{n-1-k}+Z_{n-k}).
\]
The series is absolutely summable almost surely by the first
moment bound. Projecting and iterating \eqref{eq:projected} gives
$\Pi X_n=Y_n$ since the term from the distant past tends to zero
in $L^1$. This constructs a law in $\mathcal P_\beta$ attaining
\eqref{eq:linear}. Joint continuity of $g$ in $(y,\beta)$ follows from
Hausdorff continuity in \eqref{eq:poly}--\eqref{eq:distance},
Gaussian integration and local uniform convergence in \eqref{eq:B0}.
It has at most linear growth for the optimum
and quadratic growth for WIP. Consequently both coefficients are
continuous by the uniform tails.

\subsection{An estimate for deviations from the minimizing set}

A finite controller might lower the correction in \eqref{eq:T}
by choosing an action outside $\mathcal M(y)$. We quantify the
first-order cost of doing so. In this subsection all objects refer
to the optimum.

\begin{lemma}\label{lem:growth}
For some $C<\infty$, uniformly on compact sets of $\beta$,
\begin{equation}\label{eq:growth}
 \dist(u,\mathcal M(\Pi x))^2\le C e^{C\Lambda^2} R_\beta(x,u)
 \qquad (u\in\sa_\beta(x)).
\end{equation}
On $\norm y\le D$, $D\ge1$, the Lipschitz constants in $y$ of
$F,r$ and $\mathcal M$ (Hausdorff distance) are at most $C e^{CD^2}$.
\end{lemma}
\begin{proof}
We first control variation of the action at a fixed state and then
compare minimizers at different states.

\textbf{Step 1. A lower bound for the Hessian.}
In every unit direction on $\bE$ the distributional second
derivative of $v$ is a nonnegative, nonzero measure. Indeed convexity
gives nonnegativity by restriction to parallel lines, and a zero
derivative would give affinity along all such lines by continuity,
contradicting Step~1 of \cref{lem:proj}. Convolution with a centered
normal of half the projected covariance therefore has positive
second derivative at zero in every direction. The minimum is positive
uniformly over unit directions and compact sets of $\beta$, by
continuity of the smoothed derivatives. The full Gaussian density
shifted by $\Pi m$ dominates this centered density times
$c_0 e^{-C\norm{\Pi m}^2}$, by the squared triangle inequality
in covariance coordinates. Hence on the quotient
\[
 D^2\mathcal H_v(m)\succeq c_0 e^{-C\norm{\Pi m}^2}I .
\]
For $w\in\mathcal M(\Pi x)$ the first variation toward $u$ is
nonnegative. Integrating the Hessian on the segment, using
\eqref{eq:drift} for $w$, gives
$\norm{\Pi B(u-w)}^2\le C e^{C\Lambda^2} R_\beta(x,u)$.
The equation gives
$\abs{c\T(u-w)}\le R_\beta(x,u)+C\norm{\Pi B(u-w)}$.
Since $R_\beta(x,u)\le C\Lambda$, applying \eqref{eq:distance}
to the constraints in \eqref{eq:poly} proves \eqref{eq:growth}.

\textbf{Step 2. Varying the projected state.}
Take linear lifts $x,x'$ of $y,y'$ and minimizers $u,u'$.
Suppose $b=\beta-H\T x\ge b'=\beta-H\T x'\ge0$.
Transfer a part $0\le u_0\le u$ on positive signs of $s$ of mass
$b-b'$. Then $u'+u_0$ and $u-u_0$ are feasible at $x$ and $x'$.
Set $m=F(y)$, $m'=F(y')$, $z=\Pi(A(x-x')+Bu_0)$.
The immediate costs cancel when adding the residuals. In quotient
coordinates,
\begin{align*}
 R_\beta(x,u'+u_0)+R_\beta(x',u-u_0)
 &=\mathcal H_v(m'+z)-\mathcal H_v(m')
   +\mathcal H_v(m-z)-\mathcal H_v(m)\\
 &\le C\norm z(\norm{m-m'}+\norm z)
\end{align*}
by the bounded Hessian. Step~1 bounds the first residual below by
$c_0 e^{-CD^2}\norm{m'+z-m}^2$. Since
$\norm z\le C\norm{y-y'}$, solving the quadratic inequality proves
the Lipschitz estimate for $F$. For $b\le b'\le0$ transfer negative
signs, interchanging the points if necessary. For opposite signs
split the segment at budget zero. Equation \eqref{eq:bellman}
now gives the estimate for $r$. Applying \eqref{eq:distance} in both
directions to \eqref{eq:poly} gives it for the polytopes.
\end{proof}

\subsection{A second Poisson equation}

To control the error in a stationary average, we will telescope a
correction to the first bias. We resume the common notation for
WIP and the optimum from \eqref{eq:affine}--\eqref{eq:linear}.

Let $w=\sum_{n\ge0}(Q^n g-S)$ and put
\begin{equation}\label{eq:correct}
 W(x)=B_0(\Pi x)x+w(\Pi x).
\end{equation}
For the optimum the series converges with a geometric tail times
$C(1+\norm y)$ by the coupling proof of \cref{lem:poisson}. Indeed
the quotient drift in \cref{lem:proj} gives $QL\le r_0L+C$ for a
positive $L$ comparable with $1+\norm y$, and there is a common
Gaussian component on bounded sets. For WIP use $1+\norm y^2$
and the same proof over a block, squaring the halving bound with
noise and absorbing the cross term. Thus $w-Qw=g-S$, with $W$
of at most linear growth for the optimum and quadratic growth for
WIP. Substitution of \eqref{eq:B0} and \eqref{eq:linear} gives
\begin{equation}\label{eq:W}
 W(x)+S=\min_{u\in\mathcal M(\Pi x)}
           \{\mathcal T_h(x,u)+\mathcal H_W(Ax+Bu)\}.
\end{equation}
In fact $\E[B_0(Y')AX]=(QB_0)(y)Ax$ given $X=x,U=u$.
The minimizers are precisely those in \eqref{eq:linear}.

We need regularity of $W$ even in directions where $\Gamma$ is
singular. Conditional expectation of $Z$ given $\Pi Z$ gives,
with $D_Z=\Gamma\Pi\T(\Pi\Gamma\Pi\T)^{-1}$,
\begin{equation}\label{eq:regress}
 \mathcal H_W(m)=\E\big[B_0(\Pi m+\Pi Z)(m+D_Z\Pi Z)
                              +w(\Pi m+\Pi Z)\big].
\end{equation}
Consequently $\mathcal H_W$ is smooth with derivatives of polynomial
growth by differentiation of the projected density. On a ball of
radius $D\ge1$, $W$ has Lipschitz constant bounded by a polynomial
in $D$ for WIP and by $Ce^{CD^2}$ for the optimum. To see this,
first use the smooth derivatives of $\mathcal H_h$ at $F(y)$
in \eqref{eq:affine}, then the identity $B_0=a+(QB_0)A$, in which
$QB_0$ is a smooth convolution evaluated at $F(y)$. Apply the
same argument to the expectation in \eqref{eq:linear}, using
Gaussian regression. For its minimum compare actions with nearest
points of the other polytope. The bounds follow by
\cref{lem:growth} or the explicit WIP rule, and finally
$w=g-S+Qw$ in \eqref{eq:correct}.

It follows that for some constants $b,C,c_0>0$,
\begin{equation}\label{eq:West}
 \abs{P_N W(x,u)-\mathcal H_W(Ax+Bu)}
 \le
 \begin{cases}
 Ct\Lambda^b &\text{for WIP},\\
 Ct e^{CD^2}+C e^{-c_0D^2}&\text{for the optimum if }\Lambda\le D .
 \end{cases}
\end{equation}
Indeed couple $\xi_N$ first to a centered normal with the actual
covariance $\Gamma_N=\Gamma+t\dot\Gamma$, at root mean square
cost $O(t)$ on $E$ by \cref{sec:normal}. Both noises have uniform
Gaussian tails. For WIP apply the polynomial Lipschitz bound at
the random radius covering both arguments and use Cauchy--Schwarz.
For the optimum restrict the sum of noise norms to $D$ and use
linear growth on the complement. Finally change the covariance
from $\Gamma_N$ to $\Gamma$. When $t\Lambda$ is small the projected
covariances along the segment are uniformly positive definite.
In \eqref{eq:regress} the regression matrix and density then have
bounded first derivatives in the covariance entries, with Gaussian
decay times a polynomial for the density. This comparison costs
$Ct\Lambda^b$ after increasing $b$. For larger $t\Lambda$ the
growth bound suffices with a higher power.

\subsection{Transfer of the expansion to the finite system}

We combine \eqref{eq:edge} and \eqref{eq:West}. The only tail issue
is that first moment bounds for optimal occupations alone need not
justify a second term.

\begin{proof}[Proof of \cref{th:second}]
For either policy use its $h,J,S,W$ and set
\[
 D_N(x,u)=c\T u+P_N(h+tW)(x,u)-(h+tW)(x)-J-tS.
\]
In stationarity the expected difference in biases vanishes. We
bound the expected residual in three steps.

\textbf{Step 1. WIP.}
At $u=w_\beta(x)$, \eqref{eq:poisson} and \eqref{eq:W} cancel
the constant and linear terms in $t$. Hence
$D_N=O(t^2\Lambda^b)$ by \eqref{eq:edge} and \eqref{eq:West}.
The other WIP steps have probability $O(e^{-c_0N})$ in stationarity
by \eqref{eq:tail} and cost at most a polynomial in $1/t$.
All scaled moments are bounded. Thus $\E D_N=O(t^2)$, proving
\eqref{eq:two} for WIP by \eqref{eq:slack}.

\textbf{Step 2. Arbitrary actions and a rounded minimizer.}
For the optimum let $R=R_\beta(x,u)$. Globally,
\begin{equation}\label{eq:global}
 \abs{D_N-R}\le Ct\Lambda
\end{equation}
by the projected coupling in \cref{lem:couple}, Lipschitz continuity
of $v$ and linear growth of $W$. On $\Lambda\le D$,
\begin{equation}\label{eq:local}
 \begin{aligned}
 D_N&=R+t\Phi(x,u)+O(t^2 e^{CD^2}+t e^{-c_0 D^2}),\\
 \Phi(x,u)&=\mathcal T_v(x,u)+\mathcal H_W(Ax+Bu)-W(x)-S_* .
 \end{aligned}
\end{equation}
On $\mathcal M(\Pi x)$ the minimum of $\Phi$ is zero by
\eqref{eq:W}. Its gradient in $u$ has polynomial growth.
Compare $u$ with a nearest minimizer of \eqref{eq:bellman}, using
\eqref{eq:growth} and the growth bound for minimizing actions.
This gives
\[
 R+t\Phi\ge R-Ct e^{CD^2}\sqrt R\ge-C't^2 e^{C'D^2}.
\]
Conversely choose a minimizer in \eqref{eq:linear} and round as in
\cref{sec:control}. The rounding displacement has size $O(t)$,
signed sum zero and support within the positive coordinates of
the chosen action. Thus both signs of any sufficiently small
multiple are feasible in \eqref{eq:actions}, so the first variation
of $R$ vanishes in that direction. Boundedness of the Hessian
gives $R=O(t^2)$ and the gradient bound gives
$\abs{\Phi}=O(t\Lambda^b)$ at the rounded action. Consequently the
error in \eqref{eq:local}, with enlarged constants, bounds the
negative part of $D_N$ for all actions and its absolute value on
rounded steps.

\textbf{Step 3. Stationary tails.}
For an optimal finite stationary occupation, $\E\Lambda=O(1)$
by \eqref{eq:opt}, \eqref{eq:slack}, \eqref{eq:strict} and
\eqref{eq:first}. Thus $\E R=O(t)$ by \eqref{eq:global} and
\eqref{eq:opt}. Moreover
\begin{equation}\label{eq:split}
 \Lambda\le Z_0+Z_1,\qquad Z_i\ge0,\qquad
 \E e^{c_1 Z_0^2}\le C,\qquad \E Z_1\le Ct .
\end{equation}
Indeed realize the occupation as a two-sided stationary chain
and iterate \eqref{eq:drift} from the distant past, adding
$C\norm{\xi_N}$ at each step by Lipschitz continuity. The initial
term vanishes for fixed $N$. The geometrically weighted constants
and noises have a uniform exponential square moment by convexity.
The weighted residuals have mean $O(t)$. Use the second inequality
of \eqref{eq:drift} for the current action to obtain \eqref{eq:split}.

On $\Lambda>D$, split at $\Lambda\le2Z_0$ or $\Lambda\le2Z_1$.
By \eqref{eq:global} the expected negative part there is bounded
by $Ct(e^{-c_2D^2}+t)$. For the rounded policy, use the Gaussian
tails from \eqref{eq:epochs} on rounded steps, $R=O(t^2)$ there
and the exponentially small frequency of return blocks. This gives
the same upper estimate on the expected absolute error on the tail.
Combining with Step~2, both $\E(-D_N)_+$ at the optimum and
$\E\abs{D_N}$ under the feasible policy are at most
\[
 C\big(t^2 e^{C D^2}+t e^{-c_3D^2}\big).
\]
Set $D^2=b_0\log(1/t)$ with $0<b_0<1/C$. The bound is
$O(t^{1+\delta_*})$ with $\delta_*=\min(1-Cb_0,c_3 b_0)>0$.
Apply \eqref{eq:slack} and optimality to obtain \eqref{eq:two}.

Finally, if $\JW=\JO$ at a given $\beta$, then $w_\beta$ minimizes
\eqref{eq:bellman} everywhere by \eqref{eq:equal}. The biases
agree up to a constant by the Poisson equation and the harmonicity
argument of \cref{lem:proj}. Thus $\SW-\SO$ is the integral of
the excess of $d_0(y)\T w_\beta(x)$ over its minimum in
\eqref{eq:linear}. It vanishes exactly when WIP minimizes that
objective everywhere, by continuity and full support.
For any $u\in\mathcal M(\Pi x)$, both the interior cost and
$\gamma\T u$ equal those for WIP, by \eqref{eq:poly} and
\eqref{eq:price} since $\psi$ vanishes on $\mathcal K$.
Thus costs also agree at each endpoint. At the index of the
state used by WIP the cost is zero. If only that change is free,
the budget gives $u=w_\beta(x)$. If $w_\beta(x)=0$, strictness
gives $u=0$. This proves the endpoint assertion.
\end{proof}

\section{A gain from reducing transition variance}\label{sec:variance}

The endpoint condition in \cref{th:second} can fail even for distinct
indices under \cref{def:index}. We give an example in which two
changes have the same effect on the next mean high count, and the
variance difference determines which one to use.

Take $r^0=0$, $r^1=(1,-1/20,-1,-1/20)\T$ and
\begin{equation}\label{eq:variance}
 P^0=\frac1{100}
 \begin{pmatrix}
 20&20&44&16\\15&2&66&17\\15&2&66&17\\40&47&1&12
 \end{pmatrix},\qquad
 \begin{pmatrix}P^1_{2,\cdot}\\ P^1_{4,\cdot}\end{pmatrix}
 =\frac1{100}\begin{pmatrix}20&63&1&16\\45&3&41&11\end{pmatrix}
\end{equation}
with rows $1,3$ unchanged. The active advantages in states $1,3$
are $1-\nu,-1-\nu$. For the first $k$ states active,
\eqref{eq:advantages} gives the other two,
\[
 \begin{array}{c|cc}
 k&2&4\\\hline
 0&-1/20-\nu&-1/20-\nu\\
 1&-21\nu/20&-21\nu/20\\
 2&-700\nu/257&35\nu/257\\
 3&(1309-791\nu)/771&(-875-770\nu)/771\\
 4&19/11-\nu&-25/22-\nu
 \end{array}
\]
so the indices in order are $1,0,-1,-25/22$. On each open price
interval the prescribed actions are strict. At zero, state $4$ is
also indifferent, with passivity optimal on both sides.

Call state $1$ high and group the low states into types
$\mathsf B=\{2,3\}$ and $\mathsf C=\{4\}$.
Under passivity the probabilities of entering the high state are
$q=1/5$ from high, $p_{\mathsf B}=3/20$ from $\mathsf B$ and
$p_{\mathsf C}=2/5$ from $\mathsf C$. Activation in $2$
or $4$ raises the respective probability by $d_1=1/20$.
In every row, conditional on a low destination, type $\mathsf C$ has
probability $\tau=1/5$. Since $(1-\tau)p_{\mathsf B}+\tau p_{\mathsf C}=q$, after
one deterministic step the mean high mass before activation
effects is always $q$. At quota $q$ the next high mass is at
least $q$, so WIP thereafter uses only high activations.
All rows of $(P^0)^3$ equal $p\T=(1/5,16/125,64/125,4/25)$.
Thus attraction to this singular point is uniform. Positivity of
the rows gives \eqref{eq:rank}, and \eqref{eq:strict} holds at
every price in $(0,1)$.

For $\sigma^2=q(1-q)$ and $\beta\in\R$, let $\mu$ be the invariant
law of
\begin{equation}\label{eq:scalar}
 z'=d_1(\beta-z)_++\sigma G,\qquad G\sim\gauss(0,1).
\end{equation}
For its kernel $Q$ and $g(z)=(z-\beta)_+$ put
\[
 b(z)=\sum_{n\ge0}(Q^n g(z)-Q^n g(0)),\qquad
 H_\sigma(m)=\E b(m+\sigma G).
\]
Common innovations contract distances by a factor at most $d_1$.
Starting at zero $k$ steps in the past, one more past step changes
the present value by $O(d_1^k)$ in $L^1$. The limit is stationary
and coupling from any other start gives uniqueness. The contraction
also gives convergence of the series. In particular
$\mu g+b=g+Qb$ and $\Lip(b)\le L_0=1/(1-d_1)$.

\begin{theorem}\label{th:variance}
For \eqref{eq:variance}, the order $1,4,2,3$ is within $O(e^{-cN})$
per arm of the optimum uniformly for bounded $\beta_N$. Whenever
$\beta_N\to\beta$,
\begin{equation}\label{eq:variancegap}
 N\gap(\alpha_N)\ \longrightarrow\
 d_1(p_{\mathsf C}-p_{\mathsf B})\int(\beta-z)_+H_\sigma''(d_1(\beta-z)_+)\,\mu(\dd z)>0 .
\end{equation}
Thus $\gap=\Theta(N^{-1})$ on every bounded interval of $\beta_N$,
while $\loss,\lossO$ are both of order $N^{-1/2}$.
\end{theorem}

\subsection{A comparison for integer counts}

We prove the finite-policy assertion by comparing with a rule that
can increase the success probability of any low arm, including state
$3$. At price zero the actual total slack is $v_1+u_3$, the number of
passive high arms plus the number of activations in state $3$.
Here we use unscaled counts.
Given the high count $n$ and all preceding states and actions, the
$N-n$ low types are independent, with probability $\tau$ of $\mathsf C$,
from epoch one on. This follows by conditioning first on the identities
of the high arms. The remaining type probabilities are the same in
every row.

Let the auxiliary rule make $h=(K-n)_+$ increases of size $d_1$,
giving priority to $\mathsf C$. Its cost is $g_N(n)=(n-K)_+$.
Let $Q_N$ be its transition on $n$ averaging over the current low
types. For $n\ge K$ it is $\mathrm{Bin}(N,q)$. Its bias $b_N$
satisfies $J_N+b_N=g_N+Q_N b_N$ for the stationary mean $J_N$.

\begin{lemma}\label{lem:coin}
The bias $b_N$ is convex on $\{0,\ldots,N\}$ (nondecreasing first
differences) and $L_0$-Lipschitz.
\end{lemma}
\begin{proof}
Write $\Delta f(n)=f(n+1)-f(n)$. For $n=K-h$, $0\le h<K$,
pass from $n$ to $n-1$ by adding a fresh low type to the original
$M+h$ low arms, $M=N-K$. The replaced high coin and the new low
coin before increase have the same marginal probability $q$.
The $h$ previously selected largest probabilities may still be
selected among the $h+1$ largest. Conditioning on the other coins
gives
\begin{equation}\label{eq:coin}
 Q_N f(n-1)-Q_N f(n)=d_1\E\Delta f(S_h).
\end{equation}
Here $S_h$ counts successes excluding the coin receiving the extra
increase. It includes $n-1$ high trials, the $h$ previously increased
trials, and trials with the $M$ smallest probabilities among the $M$
originally unselected types and the fresh type.

For $h+1<K$, $S_{h+1}$ stochastically dominates $S_h$. To see
this, denote the fresh type by $T$ and append an independent type
$R$ to the original sample for the comparison at $h+1$. In $S_h$
represent one remaining high coin by an unmodified coin of type $R$.
If $D$ is the multiset of the $M$ originally unselected probabilities,
the list $D\cup\{R,T\}$ in $S_h$ omits a largest member of
$D\cup\{T\}$, identifying types with probabilities. In $S_{h+1}$
a largest member of $D\cup\{R\}$ is increased and retained.
Of the remaining members and $T$, omit their largest. Its probability
is at most $\max(D\cup\{T\})$, since if $R$ remains it is at most
$\max D$. The retained list after sorting therefore dominates
coordinatewise. Use common uniform draws for the coins.

By \eqref{eq:coin}, $\Lip(Q_Nf)\le d_1\Lip(f)$ and $Q_Nf$ is
convex on $n\le K$ for convex $f$. It is constant on $n\ge K$.
At the join the left difference of $g_N+Q_N f$ is at most
$d_1 L_0<1$ if $\Lip(f)\le L_0$, while the right difference is
one. Thus $f\mapsto g_N+Q_N f$ preserves both bounds. Iterate
from zero and normalize at zero. Convergence to the bias follows
from summability of the Lipschitz constants of $Q_N^k g_N$.
\end{proof}

After observing the states any action pays $g_N(n)+e+u_3$ where
$e=v_1-g_N(n)\ge0$ and makes $h+e-u_3$ increases.
In the auxiliary problem adjust this number to $h$, changing
expected next bias by at most $d_1 L_0(e+u_3)$. Moving an increase
from $\mathsf B$ to an available $\mathsf C$ then reduces expected bias by
\[
 d_1(p_{\mathsf C}-p_{\mathsf B})\,\E\Delta^2 b_N(S)\ge0 ,
\]
where $S$ counts successes on the other $N-2$ arms. Indeed the sum
of the two probabilities is unchanged and their product decreases
by $d_1(p_{\mathsf C}-p_{\mathsf B})$. Since $d_1 L_0<1$, averaging over the
current types conditional on $n$ and the preceding history gives
\[
 \E[v_1+u_3+b_N(n')\mid n,\text{ history}]\ge
 g_N(n)+Q_N b_N(n)=J_N+b_N(n).
\]
Telescoping bounds the average total slack below by $J_N$.

The order $1,4,2,3$ realizes the auxiliary decision whenever there
are at least $h$ arms of type $\mathsf C$. For any policy, the unmodified
next high count, averaged over the current low types conditional on
$n$ and the preceding history, is $\mathrm{Bin}(N,q)$. Increases
can only raise it under common uniform draws. Thus the stationary
shortage $h/\sqrt N$ has uniform Gaussian tails for bounded
$\beta_N$. Also the probability of entering state $4$ is bounded
below by $11/100$ in all rows. Except with probability $O(e^{-cN})$
we have both $h\le N/20$ and at least $N/20$ arms in state $4$,
by the shortage bound and Hoeffding's inequality. On the exceptional
event the slack and bias errors are $O(N)$ by \cref{lem:coin}.
The order therefore pays at most $J_N+O(Ne^{-cN})$ in average
total slack. This proves the first assertion of
\cref{th:variance} after division by $N$.

\subsection{The value of an exchange}\label{subsec:exchange}

The preceding argument identifies a nearly optimal order. To
compute the size of the gain we now evaluate \eqref{eq:linear}.

\begin{proof}[Proof of \eqref{eq:variancegap}]
We first identify the optimal division of increases at the Gaussian
scale and then compare the effects of a single exchange on variance.

\textbf{Step 1. The first-order choices.}
Use coordinates $z=x_1$ and $y=\eta\T x$ with
$\eta=(q,p_{\mathsf B},p_{\mathsf B},p_{\mathsf C})\T$. They represent $\bE$, since
$H\T A=\eta\T$ and $H\T A^2=0$ on $E$. For $u$ write $l=u_2+u_4$.
The projected transition is
\[
 z'=y+d_1 l+Z_1,\qquad y'=Z_y,\qquad Z_y=\eta\T Z .
\]
Every row has mean $q$ for the output statistic $\eta$, also
conditional on the high indicator. Thus $Z_1,Z_y$ are uncorrelated, hence independent by joint
normality. Their respective variances are $19/125$ and $1/125$
by \eqref{eq:chain}, with sum $\sigma^2$.
Under WIP, $l=(\beta-z)_+$, so in stationarity $y$ has the law of
$Z_y$ independently of $z$, and $z\sim\mu$ by \eqref{eq:scalar}.

At price zero define
\[
 \tilde h(x)=g(z)-\mu g+\E b(y+d_1(\beta-z)_++Z_1).
\]
Averaging over $y$ with the law of $Z_y$ gives $b(z)$. For any
action and $m=Ax+Bu$ this gives
$\mathcal H_{\tilde h}(m)=\E b(y+d_1 l+Z_1)$.
Relative to WIP the extra immediate slack is $a_0+u_3$, where
$a_0=u_1-(z-\beta)_+\ge0$, and $l$ changes by $a_0-u_3$.
Since $d_1L_0<1$, the Bellman minimum for $\tilde h$ is attained
precisely at $a_0=u_3=0$. The increases can be divided arbitrarily
between $2$ and $4$.

At an interior price $\nu$ use $\tilde h(x)-\nu\psi x$ by
\eqref{eq:price}. This adds only $\nu\beta$ to the average cost
in the equation. For arbitrary controls, consider horizons $n$ with
bounded average cost. As in \cref{subsec:average}, \eqref{eq:strict}
and stability of $A$ give $\sum_{i=0}^n\E\norm{X_i}=O(n)$.
Choose $m\in[n-\lceil\sqrt n\rceil,n]$ with
$\E\norm{X_m}=O(\sqrt n)$. Summing the Bellman inequality to $m$
costs only $O(\sqrt n)$ in bias terms by linear growth. The remaining
costs are nonnegative, and WIP attains equality in stationarity.
Thus $\JW=\JO$ for every $\beta$. The bias agrees up to a constant
with $v$ by the harmonicity argument in \cref{lem:proj}. The
linear adjustment does not affect \eqref{eq:T}.

\textbf{Step 2. The second-order choice.}
From \eqref{eq:variance}, $b_2-b_4=(21/20)(e_2-e_3)$.
The threshold rows $2,3$ are identical, so $A(b_2-b_4)=0$
and $a(\Pi x)$ in \eqref{eq:affine} annihilates this difference at
every projected state. Thus $(QB_0)B$ in \eqref{eq:B0} does not
distinguish the two choices.

Increasing a success probability $r$ by $d_1$ changes its variance
by $d_1(1-2r)-d_1^2$. Its covariance with $\eta$ stays zero,
and the change of variance of $\eta$ is the same for either type
by the fixed conditional low split. Thus by \eqref{eq:T}, the
excess cost per unit of increase assigned to $2$ over $4$ is
\[
 d_1(p_{\mathsf C}-p_{\mathsf B})\left.\frac{\dd^2}{\dd m^2}\E b(m+Z_1)
                     \right|_{m=y+d_1(\beta-z)_+}.
\]
Here varying $m$ varies just the projected high coordinate, keeping
the projected mean of $\eta$ zero. The scalar bias $b$ is convex.
Indeed iteration of $f\mapsto g+Qf$ from zero preserves convexity
and the $L_0$ Lipschitz bound together. On each side of $\beta$
use affine substitution. At $\beta$ the left slope is at most
$d_1 L_0<1$ and the right slope is one, also for the limiting
bias. Its nonzero nonnegative second derivative measure therefore
gives a strictly positive second derivative after Gaussian smoothing.

The minimum in \eqref{eq:linear} uses only $4$ for increases, while
WIP uses $2$. Integrating over $y$ adds the independent variance
of $Z_y$ to that of $Z_1$. This gives \eqref{eq:variancegap}
by \eqref{eq:two} and continuity of the coefficients.
Here $d_1(p_{\mathsf C}-p_{\mathsf B})=1/80$ and a shortage has
positive probability by the Gaussian density. The uniform
orders follow from compactness and \cref{th:stationary,th:control}.
\end{proof}

\appendix
\crefalias{section}{appendix}
\section{Conditional coupling with a normal vector}\label{sec:normal}

We prove \cref{lem:couple}. The bound for each row must allow a
small number of draws and a singular row covariance. We work first
in unscaled counts.

\begin{proof}[Proof of \cref{lem:couple}]
We couple one binomial count at a time, combine these couplings
within each row, and then change the covariance.

\textbf{Step 1. Binomial counts.}
For fixed $0<p<1$ and $B\sim\mathrm{Bin}(n,p)$, $n\ge1$, put
$s^2=np(1-p)$. We couple $B$ with a standard normal $G$ so that
\begin{equation}\label{eq:bin}
 \E(B-np-sG)^2\le C_p
\end{equation}
uniformly in $n$. Deterministic cases require no estimate.
Add independent uniform noise on $[-1/2,1/2]$ to $B-np$ to get
$Y$ with density $f$. Inside its support define
$\tau(y)=f(y)^{-1}\int_y^\infty u f(u)\,\dd u$. Then
$\E[Y\phi(Y)]=\E[\tau(Y)\phi'(Y)]$ for smooth $\phi$ by integration
by parts, since $f\tau$ is continuous and vanishes at both endpoints. At
$y=k-np+v$, $\abs v<1/2$, we have
\[
 \tau(y)=(n-k)p+(k-np)(1/2-v)+1/8-v^2/2 .
\]
Indeed the complete bins above $k$ contribute
$\sum_{i>k}(i-np)\Prob(B=i)=(n-k)p\,\Prob(B=k)$
by the binomial recursion. Hence
$\norm{\tau(Y)-s^2}_{L^2}\le C_p s$.

For an independent standard normal $G_0$ let
$Y_r=rY+s\sqrt{1-r^2}G_0$, $0<r<1$. Differentiating for smooth
compactly supported $\phi$ and integrating by parts gives
\begin{align*}
 \frac{\dd}{\dd r}\E\phi(Y_r)
 &=r\E[(\tau(Y)-s^2)\phi''(Y_r)]=\E[\phi'(Y_r)v_r(Y_r)],\\
 v_r(z)&=\frac{r\,\E[(\tau(Y)-s^2)G_0\mid Y_r=z]}{s\sqrt{1-r^2}} .
\end{align*}
The smooth positive density $f_r$ therefore satisfies
$\partial_r f_r=-\partial_z(f_r v_r)$. The product $f_r v_r$
vanishes at infinity by the Gaussian formula and boundedness of
$Y$. Integrating to the quantile $Q_r(u)$ and differentiating its
defining identity yields $\partial_r Q_r(u)=v_r(Q_r(u))$.
By the triangle inequality and conditional Jensen inequality,
\[
 \norm{Q_1-Q_0}_{L^2(0,1)}
 \le\int_0^1\norm{v_r(Y_r)}_{L^2}\,\dd r
 \le \norm{\tau(Y)-s^2}_{L^2}/s .
\]
One can integrate first on compact subintervals and then use
quantile convergence and Fatou's lemma. The common quantile
coupling of $Y$ and $sG$, with the bounded uniform noise removed,
gives \eqref{eq:bin}.

\textbf{Step 2. Categorical counts.}
For $n$ draws from a fixed probability vector $p$, omit zero
probabilities and reveal categories successively. With remaining
mass $h$ and count $m$, the next count has conditional law
$\mathrm{Bin}(m,u)$ where $u=p_i/h$. Use \eqref{eq:bin} with a
fresh independent standard normal $G_i$. Replacing $\sqrt m$ by
$\sqrt{nh}$ costs bounded root mean square error since
$m\sim\mathrm{Bin}(n,h)$ and
$\E(\sqrt m-\sqrt{nh})^2\le\var(m)/(nh)$ for $nh>0$.
The Gaussian count fluctuations satisfy
\[
 Y_i=-u\sum_{k<i}Y_k+\sqrt{nh\,u(1-u)}\,G_i .
\]
The last centered count is minus the preceding centered sum. Inductively
the covariance is $n(\diag(p)-pp\T)$, since the preceding sum has
variance $nh(1-h)$ and covariance $np_k h$ with $Y_k$ for $k<i$.
The errors satisfy the same linear recursion with bounded $L^2$
inputs, so the full count error is bounded in $L^2$.

\textbf{Step 3. Comparing covariances.}
Sum independent couplings over the at most $2d$ rows and multiply
by $t=N^{-1/2}$. This couples $\xi_N$ to a normal of its actual
covariance $\Gamma_N$ at root mean square cost $O(t)$.
We have $\norm{\Gamma_N-\Gamma}\le Ct(\norm X+\norm U)$ by
linearity in the row proportions. Couple the two normals using
the same standard normal and their positive semidefinite square
roots. With respective eigenpairs $(\lambda_i,v_i),(\mu_j,w_j)$
on $E$, the squared Frobenius distance of the roots is
\[
 \sum_{i,j}(\sqrt{\lambda_i}-\sqrt{\mu_j})^2\abs{v_i\T w_j}^2 .
\]
Bound the squared difference by $\abs{\lambda_i-\mu_j}$ and apply
Cauchy--Schwarz for the general bound, using the same sum with
$(\lambda_i-\mu_j)^2$ for the squared distance of the covariances.
After projection under \eqref{eq:rank}, use the bound
$(\lambda_i-\mu_j)^2/\mu_j$ in projected coordinates. The couplings
compose by conditioning on the intermediate normal.

For unchanged arms alone, use Step~2 separately for each row and
replace its normal multiplier $\sqrt{p_i+t(X_i-U_i)}$ by $\sqrt{p_i}$.
The difference is at most $t\abs{X_i-U_i}/\sqrt{p_i}$. This proves
the last estimate even for singular $\Gamma$.
\end{proof}

\section{A one-step expansion on the count lattice}\label{sec:lattice}

We prove \eqref{eq:edge} under \eqref{eq:rank}. The projection
of the count lattice under $\Pi$ need not be discrete. We use
Fourier inversion on the space of the threshold draws, then add
the remaining draws after smoothing. This order of operations
also handles biases with a kink at the cut.

All estimates are uniform for bounded $\beta$. We write
$\operatorname{poly}(\Lambda)$ for a fixed polynomial bound whose
degree can increase between estimates. It suffices to consider
$t\Lambda\le\epsilon$ for sufficiently small fixed $\epsilon>0$.
Elsewhere the growth bounds for the biases and the derivatives
of their convolutions give \eqref{eq:edge} with a larger exponent.
Conditionally on $(x,u)$, write $\xi_N=Y_N+V_N$ as the independent
sums from unchanged and changed arms. Their covariances are
\begin{align*}
 \cov Y_N&=\Gamma+t\Gamma^-,& \Gamma^-&=\sum_i(x_i-u_i)C_i^{H_i},\\
 \cov V_N&=t\Gamma^+,& \Gamma^+&=\sum_i u_i C_i^{1-H_i}.
\end{align*}
In particular $\dot\Gamma=\Gamma^-+\Gamma^+$.

\paragraph{Step 1. Local probabilities.}
Let $S=\operatorname{range}\Gamma$. Join two output states by an
edge when some threshold row gives both positive probability. A
linear functional has zero variance on all these rows exactly when
it is constant on each connected component. Thus $S$ consists of
vectors summing to zero on each component. In each component choose
a root $o$ and the basis vectors $e_i-e_o$ for the nonroot vertices.
In the resulting coordinates of dimension $D=\dim S$ each draw
minus the root vector of its component is zero or a coordinate
vector. The law of $Y_N$ is supported on a translate of
$t\mathbb Z^D$. Write $\phi$ for the density of $Z$ in these
coordinates and use the corresponding coordinates for all moment
tensors on $S$.

At every node $z$ of the translated lattice we claim
\begin{equation}\label{eq:inversion}
 \begin{aligned}
 t^{-D}\Prob(Y_N=z)
   &=\phi(z)+t p_1(z)+t^2p_2(z)+O(t^3\operatorname{poly}(\Lambda)),\\
 p_1&=\tfrac12\Gamma^-:D^2\phi-\tfrac16 T:D^3\phi ,
 \end{aligned}
\end{equation}
where $p_2$ is a linear combination of derivatives of $\phi$
through order six with coefficients bounded by
$\operatorname{poly}(\Lambda)$. Keeping $p_2$ permits summation
of the uniform remainder without a logarithmic loss.

Indeed every threshold row occurs at least $cN$ times.
The product of characteristic function moduli for one unscaled
draw per row equals one on $[-\pi,\pi]^D$ only at zero. Equality
requires agreement of phases along all edges, hence agreement
with the root phase in each component. Compactness away from zero
and the positive definite quadratic term near zero then give
$\abs{\E e^{\mathrm i s\T Y_N}}\le e^{-c_0\norm s^2}$ for
$\norm s_\infty\le\pi/t$.

On $\norm s\le N^{1/16}$ the log characteristic function is
\[
 -\tfrac12 s\T\Gamma s+tA_1(s)+t^2 A_2(s)
       +O(t^3\Lambda(\norm s^4+\norm s^5)),\qquad
 A_1(s)=-\tfrac12s\T\Gamma^-s+\tfrac16 T:(\mathrm i s)^{\otimes3}.
\]
Here $A_2$ uses the third cumulants with weights $x_i-u_i$ and
the fourth cumulants with weights $p_i$, contracted with
$(\mathrm i s)^{\otimes k}/k!$ for $k=3,4$ respectively.
This follows by adding Taylor expansions of the single-draw
logarithms, whose fifth derivatives are bounded near zero.
The perturbation of the Gaussian exponent is at most
$(C\epsilon+o(1))\norm s^2$ on this ball. On exponentiating, the
multiplier of the Gaussian transform is
$1+tA_1+t^2(A_2+A_1^2/2)$ up to an error in the transform bounded
by $t^3$ times a polynomial in $\Lambda,\norm s$ times a fixed
Gaussian bound, taking $\epsilon$ small. The complementary
Fourier integral is negligible by the modulus estimate. Lattice
Fourier inversion now gives \eqref{eq:inversion} with an error
uniform in $z$.

\paragraph{Step 2. Integrating the bias.}
For a locally absolutely continuous integrable function $f$ on a
line with derivative of finite total variation, the midpoint bound is
\begin{equation}\label{eq:mid}
 \left|t\sum_{z\in b+t\mathbb Z} f(z)-\int_\R f(r)\,\dd r\right|
 \le C t^2\operatorname{Var}_{\rm tot}(f').
\end{equation}
Use a representative of $f'$ of bounded variation.
On each cell subtract the affine function through the midpoint with slope between the one-sided
derivatives there. The integrated remainder is bounded by $t^2$
times the variation on that cell, and endpoint jumps are counted
at most twice.

Apply \eqref{eq:mid} in each coordinate to $h(m_0+z)\phi(z)$
and the products with derivatives of $\phi$, at arbitrary shift
$m_0\in E$. On a coordinate line with remaining coordinates
$z_\perp$, the derivative has variation bounded by
$C(1+\norm{m_0})e^{-c_1\norm{z_\perp}^2}$. For $v$ use convexity
and the Lipschitz bound, which bounds variation of the unweighted
derivative by twice that constant. For $h_\beta$ use
\eqref{eq:poisson}. On each side of the cut the function and its
first two derivatives have at most linear growth by Gaussian
convolution followed by affine substitution. There is at most one
derivative jump on the line, of at most linear growth. On a line
contained in the cut either formula works. In both cases the
product rule and Gaussian decay give the asserted bound. Summing
with mesh weights or integrating in the other coordinates costs
a bounded factor uniformly in the translate of the lattice.

Sum \eqref{eq:inversion} on $\norm z\le C_2\sqrt{\log N}$.
The uniform remainder contributes at most
$O(t^2(1+\norm{m_0})\operatorname{poly}(\Lambda))$, since the
extra power of $t$ absorbs the logarithmic volume and linear
growth. Outside this ball use the conditional Hoeffding bound
and Gaussian tails of all density derivatives, choosing $C_2$
large. Apply \eqref{eq:mid} and absorb the $p_2$ term to obtain
\[
 \begin{aligned}
 \E h(m_0+Y_N)&=\mathcal H_h(m_0)+t\mathcal B_h(m_0)
        +O(t^2(1+\norm{m_0})\operatorname{poly}(\Lambda)),\\
 \mathcal B_h&=\tfrac12\Gamma^-:D^2\mathcal H_h
                    +\tfrac16 T:D^3\mathcal H_h .
 \end{aligned}
\]
The signs follow by differentiating the density with respect to
the shift.

\paragraph{Step 3. Changed actions.}
Take $m_0=m+V_N$, $m=Ax+Bu$. The independent centered terms of
$V_N$ have size $O(t)$ and number at most $C\Lambda/t$.
Consequently
\[
 \norm{\E V_N^{\otimes3}}\le Ct^2\Lambda,\qquad
 \E\norm{V_N}^k\le C_k(t\Lambda)^{k/2}\quad(k\ge2)
\]
by centering for the signed third moment and Hoeffding's inequality
for absolute moments. By \eqref{eq:rank} the derivatives of every
fixed order of $\mathcal H_h$ on $E$ have at most linear growth.
Taylor expansion through degree three for $\mathcal H_h$ and
degree one for $\mathcal B_h$ gives
\begin{align*}
 \E\mathcal H_h(m+V_N)&=\mathcal H_h(m)+
   \tfrac{t}{2}\Gamma^+:D^2\mathcal H_h(m)
        +O(t^2\operatorname{poly}(\Lambda)),\\
 \E\mathcal B_h(m+V_N)&=\mathcal B_h(m)+O(t\operatorname{poly}(\Lambda)).
\end{align*}
This uses the signed third moment in the cubic term. The two
covariance terms add to the one in \eqref{eq:T}, proving
\eqref{eq:edge}. \hfill$\square$

\section*{Supplementary material}
The supplement contains exact rational data for the examples in
\cref{sec:point,sec:data,sec:variance}, the coordinates of
\cref{fig:orbit}, and code for checking the finite calculations.

\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

\end{document}